\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother
\newcommand{\papercontents}{{\setcounter{tocdepth}{1}\hypersetup{linkcolor=black}\tableofcontents}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cO}{\mathcal{O}}
\DeclareMathOperator{\Pic}{Pic}

\usepackage{tikz}
\title[Algebraic reduction and bielliptic fibers]{Algebraic reduction of compact complex threefolds and fibrations by bielliptic surfaces}
\author{Ryosuke Adachi}
\email{ryosuke.adc38@gmail.com}
\urladdr{https://orcid.org/0009-0004-2953-4345}
\date{December 27, 2026}
\begin{document}
\begin{abstract}
\leavevmode
Let $X$ be a compact connected complex threefold with $b_2(X)=0$ and positive Euler number, for example a complex structure on $S^6$.
We prove that if $X$ has a nonconstant meromorphic function, then its algebraic reduction is a holomorphic map $X\to\mathbb P^1$ and every smooth fiber is a complex two-torus.
Campana, Demailly and Peternell excluded bielliptic fibers using Kawai's assertion that the Albanese maps of the fibers come from a relative Albanese map.
We use a topological bound instead: if a compact complex threefold $Y$ with $b_1(Y)=0$ is fibered over a curve and all smooth fibers are bielliptic surfaces, then $b_2(Y)\ge1$.
For every bielliptic surface $P$, equality holds for some algebraic reduction $M\to\mathbb P^1$ with all smooth fibers isomorphic to $P$.
Kawai's assertion fails for suitable $M$: no meromorphic map induces the Albanese maps of the general fibers, even after a finite base change.
\end{abstract}
\maketitle
\papercontents

\section{Introduction}\label{sec:introduction}

Let $X$ be a compact connected complex threefold, and write $\mathcal M(X)$ for its field of meromorphic functions.
For $X$ diffeomorphic to $S^6$, Campana, Demailly and Peternell \cite{CDP98,CDP20} proposed obstructions under which $\mathcal M(X)=\C$.
However, Claude and Alp\"oge \cite{AC26} and Viaclovsky \cite{Vi26a} have announced complex structures on $S^6$ with a holomorphic map $f\colon X\to\PP^1$ whose smooth fibers are complex two-tori and with $\mathcal M(X)=f^*\mathcal M(\PP^1)$.
We show that $\mathcal M(X)\ne\C$ always forces such a map $f$, not only on $S^6$ but whenever $b_2(X)=0$ and the Euler number $e(X)$ is positive.
The delicate case is that of bielliptic fibers.
We exclude it by proving that $b_2(X)\ge1$ whenever $b_1(X)=0$ and $X$ is fibered over a curve with bielliptic smooth fibers.
This bound is sharp.

\subsection{Results}\label{subsec:results}
Throughout, threefolds and surfaces are compact connected complex manifolds.
We write $a(X)$ for the algebraic dimension, $e(X)$ for the topological Euler number and $b_i(X)$ for the Betti numbers.
A \emph{fibration} is a proper surjective holomorphic map with connected fibers.
A \emph{smooth fiber} lies over a regular value, and a \emph{critical fiber} lies over a critical value.
A property holds for a \emph{general} point if it holds outside a proper closed analytic subset.
An \emph{algebraic reduction} is a meromorphic map onto a projective manifold inducing an isomorphism of meromorphic function fields, with connected general fibers.
Its target has dimension $a(X)$ and is unique up to bimeromorphism.

\begin{theorem}\label{thm:main}
Let $X$ be a threefold with $b_2(X)=0$, $e(X)>0$ and $a(X)>0$.
Then $b_1(X)=b_3(X)=0$, $e(X)=2$ and $a(X)=1$.
The algebraic reduction of $X$ is a holomorphic map $f\colon X\to\PP^1$ with connected fibers.
Every smooth fiber is a complex two-torus.
Every irreducible hypersurface of $X$ is a component of a fiber.
\end{theorem}

In particular, this applies to every complex structure on $S^6$ with $\mathcal M(X)\ne\C$.
The main step is to determine the smooth fibers.
When $b_1(X)=0$, this step needs no assumption on the sign of $e(X)$.

\begin{theorem}\label{thm:dichotomy}
Suppose $X$ is a threefold with $b_1(X)=b_2(X)=0$, $a(X)=1$ and holomorphic algebraic reduction $f\colon X\to\PP^1$.
Either all smooth fibers are complex two-tori or all are Hopf surfaces.
In the latter case, $e(X)=0$ and $b_3(X)=2$.
\end{theorem}

The smooth fibers are diffeomorphic to each other, and surface classification leaves the classes in \cref{tab:classes}.
The Hopf case occurs by \cref{ex:hopf-fibres}.

\begin{table}[ht]
\centering
\caption{Smooth fibers under the hypotheses of \cref{thm:dichotomy}.}\label{tab:classes}
\begin{tabular}{@{}lll@{}}
\toprule
Surface & Conclusion & Argument\\
\midrule
Complex torus & occurs & examples in \cite{AC26,Vi26a}\\
Inoue & excluded & a closed one-form (\cref{sec:inoue})\\
Kodaira, either type & excluded & normalized periods (\cref{sec:kodaira})\\
Hopf & $e(X)=0$ & vanishing on fibers (\cref{sec:hopf})\\
Bielliptic & excluded & a square-zero class (\cref{sec:bound})\\
\bottomrule
\end{tabular}
\end{table}

The bielliptic case yields a sharp bound even when the map is not an algebraic reduction.

\begin{theorem}\label{thm:bound}
Let $X$ be a threefold with $b_1(X)=0$ and let $f\colon X\to C$ be a fibration over a smooth compact connected curve.
If every smooth fiber is a bielliptic surface, then $b_2(X)\ge1$.

For every bielliptic surface $P$, there is a threefold $M$ with holomorphic algebraic reduction $\varphi\colon M\to\PP^1$ such that all its smooth fibers are isomorphic to $P$ and
\[
  b_1(M)=0,\qquad b_2(M)=1,\qquad b_3(M)=4,\qquad e(M)=0 .
\]
Every divisor on $M$ is supported in fibers.
There are exactly two critical fibers, each reduced with two smooth components meeting transversely along an elliptic curve.
\end{theorem}

For the lower bound, we study how a class of degree two and square zero extends across the critical fibers.
For equality, we modify a product near two fibers.

The Albanese map of a bielliptic surface is a fibration over an elliptic curve, and we call its fibers Albanese fibers.
Bielliptic smooth fibers were previously excluded by combining these maps into a relative Albanese map.
The examples show that such a map need not exist.
We call a meromorphic map constant on a set if it is constant where it is defined.

\begin{proposition}\label{prop:kawai}
For each bielliptic surface $P$, the example $\varphi\colon M\to\PP^1$ in \cref{thm:bound} can be chosen with the following property.
Take any finite surjective map $C\to\PP^1$ from a smooth connected curve and normalize the pullback of $\varphi$.
If a meromorphic map from this normalization to a complex space is constant on each Albanese fiber of a general surface fiber, it is constant on that surface fiber.
\end{proposition}

Thus the Albanese maps of the fibers of $\varphi$ do not come from a meromorphic map on $M$, even after a finite base change.

\subsection{Relation to earlier work}\label{subsec:earlier}
The assertion of \cref{thm:main} on the smooth fibers has appeared before.
To exclude bielliptic fibers, the earlier proofs rely on a relative Albanese map, which need not exist.
We use the bound in \cref{thm:bound} instead.

\emph{Earlier statements.}
Campana, Demailly and Peternell \cite[Theorem~3.14]{CDP98} consider a threefold with $b_2=0$ and a holomorphic algebraic reduction onto a curve.
They state that if the general smooth fiber is not a torus, then $b_3=2$ and every smooth fiber is an Inoue surface or a Hopf surface of algebraic dimension zero.
Once the reduction is known to be holomorphic, this and \cref{prop:all-fibres} imply the assertion on the smooth fibers.
A preprint contributed by Alderliefste \cite[Theorem~1]{Hex161} states \cref{thm:main} with the torus property for the general fiber and refers to another \cite{Hex159}.
Under the hypotheses of \cref{thm:dichotomy}, the latter allows only complex tori and Hopf surfaces of algebraic dimension zero as very general fibers \cite[Proposition~6.18]{Hex159}.
We make no assertion about the algebraic dimension of the Hopf surfaces.
For threefolds with $b_1=b_2=0$ and $b_3\ne2$, Honda and Viaclovsky \cite[Theorem~1.1]{HV26} exclude surjective holomorphic maps onto surfaces.

\emph{The bielliptic case.}
Both Campana, Demailly and Peternell \cite[(3.5), p.~86]{CDP98} and the preprint \cite[Proposition~6.7]{Hex159} exclude bielliptic fibers by a proposition of Kawai on relative Albanese maps \cite[Proposition~2, p.~605]{Ka69}.
Fujiki \cite[p.~789 and Section~3]{Fuj02} questioned its proof and gave a counterexample with fibers bimeromorphic to ruled surfaces of genus one.
\Cref{prop:kawai} gives counterexamples in which the smooth fibers are bielliptic and the fibration is the algebraic reduction.
The later paper of Campana, Demailly and Peternell \cite[Corollary~5.3]{CDP20} refers to Proposition~3.6 of \cite{CDP98}, which does not treat bielliptic surfaces.

\emph{Other statements in question.}
Campana, Demailly and Peternell \cite[p.~1]{CDP20} and Lehn, Rollenske and Schinko \cite[Remark~3.7]{LRS18} discuss a problem with Lemma~1.5 of \cite{CDP98}.
Peternell \cite[p.~1]{Pe26} reports that Honda and Viaclovsky found a monodromy issue in Lemma~3.2 of \cite{CDP98}.
We use neither lemma.
We also do not use the bound for holomorphic reductions in \cite[Theorem~2.2(c)]{CDP20}, which conflicts with the announced torus fibrations on $S^6$.
For nonholomorphic meromorphic maps, we use a separate theorem of Lehn, Rollenske and Schinko \cite[Theorem~3.1]{LRS18}.
Campana, Demailly and Peternell \cite[Theorem~2.1]{CDP20} also state it for the projective line.

\emph{Methods.}
The count of components in \cref{lem:components} appears in the manuscript of Claude and Alp\"oge \cite[pp.~90--91]{AC26}.
The lemmas on real and integral classes and on linear systems and the arguments for Inoue and Hopf surfaces draw on the preprints \cite{Hex159,Hex161} contributed by Alderliefste.
These name AI systems as authors and report no human verification, and we include the proofs.
For Kodaira surfaces, we use the normalized volume form.

\subsection{Outline}\label{subsec:outline}
\Cref{sec:preliminaries,sec:fibrations,sec:reduction} give the surface and fibration results and reduce the problem to the six classes.
\Cref{sec:inoue,sec:kodaira,sec:hopf} treat Inoue, Kodaira and Hopf surfaces.
\Cref{sec:bielliptic,sec:bound} establish the lower bound, and \cref{sec:kawai} constructs the examples and proves \cref{prop:kawai}.
\Cref{sec:proofs} completes the proofs of \cref{thm:main,thm:dichotomy}.

\subsection{Notation}\label{subsec:notation}
We distinguish a fiber from its support to keep track of multiplicities.
Complex spaces are Hausdorff and have a countable basis of their topology.
For a fibration $f\colon X\to\PP^1$ and $c\in\PP^1$, the \emph{fiber} $X_c$ is the full fiber, a divisor in $X$, and its \emph{support} is the corresponding reduced divisor.
A multiple fiber is critical even when its support is smooth.
A property holds for a \emph{very general} point if it holds outside a countable union of proper closed analytic subsets.
\Cref{tab:notation} lists the symbols attached to a fibration.

\begin{table}[ht]
\centering
\caption{Notation for a fibration $f\colon X\to\PP^1$ and for a complex space $Y$.}\label{tab:notation}
\begin{tabular}{@{}lp{0.72\textwidth}@{}}
\toprule
Symbol & Meaning \\
\midrule
$B$ & the set of regular values in $\PP^1$, the complement of a finite set \\
$\Delta$, $t$, $c$ & a small open disk in $\PP^1$, its coordinate and its center \\
$\Delta^*$ & $\Delta\setminus\{c\}$ \\
$X_\Delta$, $X_\Delta^*$, $X_B$ & $f^{-1}(\Delta)$, $f^{-1}(\Delta^*)$, $f^{-1}(B)$ \\
$\iota$ & each of the maps from $H^1(Y,\Z)$, $H^1(Y,\R)$ and $H^1(Y,\C)$ to $H^1(Y,\cO_Y)$ induced by the inclusion of the constants \\
$\Pic^0(Y)$ & the image of $H^1(Y,\cO_Y)$ in the Picard group of $Y$ \\
$K$, $\kappa$ & canonical bundle, Kodaira dimension \\
\bottomrule
\end{tabular}
\end{table}

The disk $\Delta$ is chosen so that $c$ is its only possible critical value and so that $X_\Delta$ retracts onto the support of $X_c$ as in \cref{subsec:tools}.
A proper closed analytic subset of $B$ is discrete and countable, so a closed analytic condition that holds for uncountably many points of $B$ holds on all of $B$.
We say \emph{bielliptic} for the surfaces that the older literature calls hyperelliptic.

\subsection{AI disclosure}\label{subsec:ai}
The proofs of the main results were found with GPT-6.3 Astra and Claude Fable~5.2.
The text, the comparison with the literature and the review of the manuscript were produced with GPT-6.3 Astra, Claude Fable~5.2 and Claude Opus~5.6.
The author directed the research, chose the problem and the standards for publication, and edited the manuscript.
The author is responsible for the submission.
\section{Surfaces and the results we quote}\label{sec:preliminaries}

We collect results on compact complex surfaces, direct images and the topology of fiber supports.

\subsection{Classes of surfaces}\label{subsec:surfaces}

We describe the classes of surfaces with vanishing Euler number and Kodaira dimension at most zero.
A surface is \emph{minimal} if it contains no smooth rational curve of self-intersection $-1$.
An \emph{elliptic fibration} is a fibration of a surface over a smooth curve whose general fiber is an elliptic curve.
A surface is of \emph{class VII} if $b_1=1$ and $\kappa=-\infty$.
Minimality is not part of this definition.

By the Enriques--Kodaira classification \cite[Chapter~VI, Theorem~1.1]{BHPV04} (see also \cite[Theorem~2.2, p.~843]{Pe21}), a minimal surface with $\kappa=-\infty$ is rational, ruled or of class VII.
A minimal surface with $\kappa=1$ has an elliptic fibration, and a surface with $\kappa=2$ is projective.
A minimal surface with $\kappa=0$ is a complex torus, a K3 or Enriques surface, a bielliptic surface or a Kodaira surface (primary or secondary).
K3 surfaces and Enriques surfaces have $b_1=0$.
For all these minimal surfaces of Kodaira dimension zero, $K^{12}$ is trivial.
The canonical bundle itself is trivial exactly for tori, K3 surfaces and primary Kodaira surfaces \cite[Table~10, p.~244]{BHPV04}.

A bielliptic surface is a quotient $(E'\times E'')/G$ of a product of two elliptic curves by a finite group $G$ that acts freely \cite[Theorem~13.1, Lemma~13.2 and p.~57]{Ci19}.
An element acts by
\[
 g(v,z)=(v+h_g,\rho_g z+k_g),
\]
where $G$ acts faithfully on $E'$ by translations and faithfully on $E''$ with $E''/G\cong\PP^1$, so some $\rho_g$ is nontrivial.
Projection to $E'/G$ is the Albanese map.
Indeed, its fibers are connected and invariant forms on the product give irregularity one, so the induced isogeny from the Albanese torus has degree one.
The surface is K\"ahler with $b_1=2$, so $h^1(\cO)=1$.

A primary Kodaira surface is a topologically nontrivial principal bundle, with an elliptic curve as fiber, over an elliptic curve \cite[Theorem~2.12]{CS26}, \cite[Section~6]{FN05}.
It has $h^1(\cO)=2$ \cite[Section~1]{SS01} and $h^0(\Omega^1)=1$ \cite[Theorem~2.5]{OVV18}.
A secondary Kodaira surface has $b_1=1$ and a finite unramified cover that is a primary Kodaira surface \cite[p.~399]{FN05}.
It has $b_2=0$ but is not of class VII.

A \emph{Hopf surface} is a surface whose universal cover is $\C^2\setminus\{0\}$.
Each deck transformation extends to an automorphism of $\C^2$ fixing $0$ by Hartogs' theorem applied to the transformation and its inverse.
We call such a deck transformation a \emph{contraction} if its iterates map the closed unit ball into arbitrarily small neighborhoods of $0$.
The fundamental group of a Hopf surface contains a contraction $\psi$ that generates a subgroup of finite index \cite[p.~222]{Kt75}.
In suitable global coordinates on $\C^2$, such a contraction has the form
\begin{equation}\label{eq:contraction}
\psi(x,y)=(a_1x+by^m,\,a_2y),\qquad 0<|a_1|\le|a_2|<1,\quad m\ge1,\quad b\,(a_1-a_2^m)=0
\end{equation}
\cite[p.~7]{SS01}.
A Hopf surface is \emph{primary} if its fundamental group is generated by a contraction.

The \emph{Inoue surfaces} are the surfaces $S_M$, $S^{(+)}_{N,p,q,r;u}$ and $S^{(-)}_{N,p,q,r}$ constructed in \cite[\S\S2--4]{In74}.
They are quotients of the product of the upper half plane $\mathbb H$ with $\C$.

\Cref{tab:surfaces} compares the six classes of possible smooth fibers.

\begin{table}[ht]
\centering
\caption{Six classes of minimal surfaces with $e=0$.}\label{tab:surfaces}
\begin{tabular}{@{}lcclc@{}}
\toprule
Class of surface & $b_1$ & $b_2$ & Canonical bundle or $\kappa$ & Section \\
\midrule
Complex torus & $4$ & $6$ & trivial & \ref{sec:proofs} \\
Primary Kodaira surface & $3$ & $4$ & trivial & \ref{sec:kodaira} \\
Bielliptic surface & $2$ & $2$ & nontrivial, $K^{12}$ trivial & \ref{sec:bielliptic} \\
Secondary Kodaira surface & $1$ & $0$ & nontrivial, $K^{12}$ trivial & \ref{sec:kodaira} \\
Inoue surface & $1$ & $0$ & $\kappa=-\infty$ & \ref{sec:inoue} \\
Hopf surface & $1$ & $0$ & $\kappa=-\infty$ & \ref{sec:hopf} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Quoted statements}\label{subsec:quoted}

We use two results on meromorphic functions and maps and then recall the surface theory needed for the smooth fibers.

\begin{proposition}[{\cite[Lemma~1.4, p.~79]{CDP98}}]\label{fact:moishezon}
Let $Y$ be a compact connected complex manifold of positive dimension with $a(Y)=\dim Y$.
Then $b_2(Y)>0$.
\end{proposition}

\begin{proposition}[{\cite[Theorem~3.1]{LRS18}}]\label{fact:nonholomorphic}
Let $X$ be a threefold with $b_2(X)=0$.
Suppose that there is a non-holomorphic meromorphic map from $X$ onto a smooth curve.
Then $c_3(X)=0$, and hence $e(X)=0$.
\end{proposition}

\begin{proposition}[{\cite[Theorem~1.1, p.~2]{Te07}}]\label{fact:class-vii}
Let $S$ be a surface of class VII with $b_2(S)=0$.
Then $S$ is a Hopf surface or an Inoue surface.
\end{proposition}

Teleman \cite[p.~2]{Te07} attributes the statement of \cref{fact:class-vii} to Bogomolov and the complete proofs to Teleman and to Li, Yau and Zheng.

A smooth proper family of compact complex manifolds is \emph{locally complete} at a point $u_0$ of its base if it has the following property.
Every smooth proper family whose fiber over a point $c_0$ is isomorphic to the fiber over $u_0$ is, near $c_0$, the pullback of the given family by a holomorphic map of the bases that sends $c_0$ to $u_0$.

\begin{proposition}[Inoue {\cite[\S\S2--4]{In74}}]\label{fact:inoue}
Let $S=(\mathbb H\times\C)/\pi_1(S)$ be an Inoue surface, and let $w$ be the coordinate of $\mathbb H$.
Write $T_S$ for the holomorphic tangent bundle of $S$.
Then the following hold.
\begin{enumerate}
\item\label{it:inoue-group} The group $\pi_1(S)$ has a normal subgroup $\Gamma$ with $\pi_1(S)/\Gamma\cong\Z$, and $\Gamma$ is isomorphic to $\Z^3$ or to a lattice in the real Heisenberg group.
A generator of $\pi_1(S)/\Gamma$ acts on $\Gamma^{\mathrm{ab}}\otimes\Q$ with a real eigenvalue $\nu>1$.
\item\label{it:inoue-affine} Every element of $\pi_1(S)$ acts on the first coordinate by $w\mapsto\lambda w+\mu$ with $\lambda>0$ and $\mu$ real.
Among these transformations are $w\mapsto\nu w$ and a nonzero translation.
\item\label{it:inoue-rigid} If $S$ is of type $S_M$ or $S^{(-)}_{N,p,q,r}$, then $H^1(S,T_S)=0$.
\item\label{it:inoue-family} For fixed $N,p,q,r$, the surfaces $S^{(+)}_{N,p,q,r;u}$ with $u\in\C$ form a smooth family over $\C$ that is locally complete at every point.
The family is the quotient of $\mathbb H\times\C\times\C$, with $u$ as the third coordinate, by a group that leaves $u$ fixed and whose generators act on the first coordinate independently of $u$.
\end{enumerate}
\end{proposition}

The groups $\pi_1(S)$ of the three families are given in \cite[(16), (18), (21), pp.~273, 276, 279]{In74}.
For item \ref{it:inoue-rigid} of \cref{fact:inoue}, see \cite[Propositions~2 and~5, pp.~274 and~280]{In74}.
For item \ref{it:inoue-family}, see \cite[Proposition~4, p.~278]{In74}.

The following special case of Kodaira--Spencer rigidity suffices for the two rigid types.

\begin{lemma}\label{fact:rigidity}
Let $g\colon Y\to\Delta$ be a proper holomorphic submersion onto a disk and let $S$ be its central fiber.
If $H^1(S,T_S)=0$, then $g$ is a product over a smaller disk.
\end{lemma}

\begin{proof}
Let $T_{Y/\Delta}$ be the vertical tangent bundle.
The exact sequence for multiplication by the disk coordinate $t$ shows that $t$ acts surjectively on the central stalk of $R^1g_*T_{Y/\Delta}$.
By coherence and Nakayama's lemma, this direct image vanishes near the center.
The tangent sequence therefore gives a holomorphic lift of $\partial/\partial t$ after shrinking the disk.
The local flow from $S$ exists for a uniform time by compactness and gives a product by the inverse function theorem and properness.
\end{proof}

An elliptic fibration is \emph{relatively minimal} if no fiber contains a smooth rational curve of self-intersection $-1$.

\begin{proposition}[Kodaira, see {\cite[Section~3, (3.1)]{CS26}}]\label{fact:elliptic-fibres}
Let $g\colon Z\to C$ be a relatively minimal elliptic fibration, and let $k_1E_1,\dots,k_lE_l$ be the multiple fibers, with multiplicities $k_i\ge2$.
Then there is a line bundle $L$ on $C$ of degree $\deg K_C+\chi(\cO_Z)$ such that $K_Z\cong g^*L\otimes\cO_Z\bigl(\sum_i(k_i-1)E_i\bigr)$.
Moreover, $e(Z)=12\chi(\cO_Z)\ge0$.
We have $e(Z)=0$ if and only if every critical fiber is a multiple of a smooth elliptic curve.
\end{proposition}

\subsection{Analytic and topological tools}\label{subsec:tools}

We use coherence of higher direct images under proper holomorphic maps \cite[Chapter~IX, Theorem~5.1]{De12}.
Let $g\colon Y\to C$ be a proper flat map to a smooth curve and $W$ a vector bundle on $Y$.
Write $\mathcal F^i=R^ig_*W$.
At $c\in C$ with local parameter $t$, multiplication by $t$ gives
\[
0\longrightarrow\mathcal F^i_c/t\mathcal F^i_c
\longrightarrow H^i(Y_c,W|_{Y_c})
\longrightarrow\ker(t\colon\mathcal F^{i+1}_c\to\mathcal F^{i+1}_c)
\longrightarrow0 .
\]
Outside a discrete subset of $C$, the dimension of $H^i(Y_c,W|_{Y_c})$ equals the generic rank of $\mathcal F^i$.
At points of this subset, the dimension is at least that rank.
If a dimension is constant, the corresponding direct image is locally free and commutes with restriction to points.
A surjective holomorphic map from a connected complex manifold to a smooth curve is flat since a local parameter pulls back to a nonzerodivisor.

We also use top-degree base change for a proper flat map to a smooth base of arbitrary dimension with fibers of dimension two.
All direct images of a vector bundle in degrees above two vanish, and the second commutes with restriction to points.
Indeed, cut the base by one coordinate at a time.
Starting at the point and working back, the same multiplication sequence and Nakayama's lemma give vanishing above degree two at each step.
The sequence in degree two then gives the asserted isomorphisms.

On a compact hypersurface $D$ in a manifold $Y$, we use Serre duality \cite[Theorem~2, pp.~82--83, and pp.~89--91]{RR70}.
The local complete intersection calculation there gives the dualizing sheaf
\[
 \omega_D=\mathcal{E}\!xt^1_Y(\cO_D,K_Y)\cong K_Y(D)|_D .
\]
Indeed, dualizing the resolution $\cO_Y(-D)\to\cO_Y$ against $K_Y$ gives the cokernel of $K_Y\to K_Y(D)$, also for reducible or nonreduced $D$.
For a vector bundle, the duality pairing is perfect since coherent cohomology on $D$ is finite-dimensional.
We use Riemann--Roch on compact complex manifolds, including Noether's formula on surfaces, by taking the target to be a point in \cite[Theorem~1.1]{BSW21}.

For a normal surface, we use minimal resolution and negative definiteness of the intersection matrix of exceptional curves \cite[Chapter~III, (2.1), (6.1) and (6.2), pp.~91 and~106]{BHPV04}.
On a hypersurface of dimension two, a section of a line bundle extends uniquely across a finite set.
Indeed, trivialize the bundle near each point and use a finite projection to a bidisk given by Weierstrass preparation.
The direct image of the structure sheaf is free with the usual polynomial basis, so the coefficients extend by Hartogs' theorem.

Analytic subsets of a manifold admit compatible local triangulations by \cite[Theorem~2, p.~464]{Loj64}, applied to a locally finite collection.
In particular, they are locally contractible.
For the retraction in \cref{subsec:notation}, take a simplicial neighborhood retracting to the central support inside the tube $X_\Delta$.
It contains a smaller tube by properness.
Over the punctured disk, radial contraction into that smaller tube lifts by the smooth fiber bundle structure, keeping a neighborhood of the central support fixed.
Following the lifted contraction by the retraction gives the desired homotopy in $X_\Delta$.

We use three facts on periods.
First, let $A$ be an elliptic curve.
A basis $(a,b)$ of $H_1(A,\Z)$ is \emph{positively oriented} if the quotient $\int_b\psi/\int_a\psi$ has positive imaginary part for a nonzero holomorphic one-form $\psi$ on $A$.
For closed one-forms $\phi_1,\phi_2$ on $A$ and such a basis,
\begin{equation}\label{eq:bilinear}
\int_A\phi_1\wedge\phi_2=\int_a\phi_1\int_b\phi_2-\int_b\phi_1\int_a\phi_2 .
\end{equation}
Indeed, both sides depend only on the cohomology classes.
For forms with constant coefficients on $A=\C/\Lambda$, the left side is the value of $\phi_1\wedge\phi_2$ on the positively oriented parallelogram spanned by $a$ and $b$.

Second, let $Y$ be a compact complex manifold.
The projection of forms to type $(0,q)$ commutes with the differentials $d$ and $\bar\partial$.
It is therefore a morphism from the de Rham resolution of $\C$ to the Dolbeault resolution of $\cO_Y$ that extends the inclusion of $\C$ in $\cO_Y$.
Hence $\iota$ sends the class of a closed one-form $\phi$ to the Dolbeault class of its part $\phi^{0,1}$ of type $(0,1)$.
In particular, $\iota$ vanishes on the class of a closed holomorphic one-form.

Third, let $g\colon Y\to\Delta$ be a proper holomorphic submersion onto a disk.
By Ehresmann's theorem \cite[Proposition, p.~154]{Ehr}, $g$ is a differentiable product, so the inclusion of each fiber $Y_c$ induces isomorphisms of fundamental groups and of homology.
Let $\psi$ be a holomorphic section of $\Omega^1_{Y/\Delta}$ whose restriction $\psi_c$ to each fiber is closed, and let $a\in H_1(Y,\Z)$.
Then the function $c\mapsto\int_a\psi_c$ is holomorphic on $\Delta$.
To see this near a point $c_0$, represent $a$ by a loop in $Y_{c_0}$ that is a union of arcs $A_1,\dots,A_n$ in cyclic order.
Choose them such that $A_j$ lies in a chart $U_j$ of $Y$ in which $g$ is the projection of the product of a polydisk and a disk.
On $U_j$, integration of $\psi$ along the segments of the polydisk from its center gives a holomorphic function $\phi_j$ whose differential along the fibers of $g$ is $\psi$.
Let $s_j$ be a holomorphic section of $g$ near $c_0$ through the common endpoint of $A_j$ and $A_{j+1}$, with values in $U_j\cap U_{j+1}$.
For $c$ near $c_0$, arcs in $U_j\cap Y_c$ from $s_{j-1}(c)$ to $s_j(c)$ form a loop in the class $a$.
Hence $\int_a\psi_c=\sum_j\bigl(\phi_j(s_j(c))-\phi_j(s_{j-1}(c))\bigr)$, which is holomorphic in $c$.
\section{Fibrations over the projective line}\label{sec:fibrations}

For a fibration of a threefold over $\PP^1$, we construct line bundles of infinite order on the fibers, count the components of the fibers, and give a criterion for the Euler number to vanish.

For a complex space $Y$ and a class $u\in H^1(Y,\cO_Y)$, we write $\exp(2\pi iu)\in\Pic(Y)$ for the image of $u$ under the map induced by $\cO_Y\to\cO_Y^*$, $h\mapsto e^{2\pi ih}$.
By the exponential sequence, $\exp(2\pi iu)$ is trivial if and only if $u=\iota(y)$ for some $y\in H^1(Y,\Z)$.
If $u=z\,\iota(x)$ with $z\in\C$ and $x\in H^1(Y,\Z)$, then $\exp(2\pi iu)$ is the flat line bundle with character $e^{\pm2\pi izx(\cdot)}$, where the sign depends on the convention.

If $X$ is a threefold with $b_2(X)=0$, then $H^2(X,\Z)$ is finite.
Since $\Pic^0(X)$ is the kernel of the first Chern class, we have (see \cite[Lemma~3.6]{LRS18})
\begin{equation}\label{eq:torsion-chern}
L^{\otimes|H^2(X,\Z)|}\in\Pic^0(X)\qquad\text{for every }L\in\Pic(X).
\end{equation}

\subsection{Line bundles on compact complex spaces}\label{subsec:line-bundles}

\Cref{lem:vanishing-twist,lem:real-classes} concern a single compact complex space, and we apply them to threefolds, to fibers and to components of fibers.

\Cref{lem:vanishing-twist} is the irreducible reduced case of \cite[Proposition~1.1, p.~78]{CDP98}.
\begin{lemma}\label{lem:vanishing-twist}
Let $Y$ be an irreducible reduced compact complex space, let $D$ be a nonzero effective Cartier divisor on $Y$, and let $E$ be a holomorphic vector bundle on $Y$.
Then $H^0(Y,E(-nD))=0$ for all sufficiently large $n$.
\end{lemma}

\begin{proof}
The decreasing subspaces $H^0(Y,E(-nD))$ of $H^0(Y,E)$ stabilize by finite dimensionality.
At a point $p$ of the support of $D$, a local equation of $D$ generates a proper ideal $I\subset\cO_{Y,p}$.
The germ of any section in the intersection lies in $I^nE_p$ for every $n$, hence vanishes by Krull's intersection theorem.
The section vanishes identically by the identity theorem on the reduced irreducible space $Y$.
\end{proof}

\begin{lemma}\label{lem:real-classes}
Let $Y$ be a compact connected complex space, possibly not reduced.
Then the following hold.
\begin{enumerate}
\item\label{it:real-injective} The map $\iota\colon H^1(Y,\R)\to H^1(Y,\cO_Y)$ is injective.
\item\label{it:infinite-order} Let $x\in H^1(Y,\Z)$ be nonzero and let $r$ be an irrational real number.
Then $\exp(2\pi ir\,\iota(x))$ has infinite order in $\Pic(Y)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:real-injective} Restriction to the reduction $Y_{\mathrm{red}}$ leaves real cohomology unchanged.
The natural map $H^1(Y,\R)\to H^1(Y_{\mathrm{red}},\cO_{Y_{\mathrm{red}}})$ factors through $H^1(Y,\cO_Y)$, so we may assume $Y$ reduced.
After refinement, a real cocycle representing a class in the kernel of $\iota$ has the form $a_{ij}=h_i-h_j$ with $h_i$ holomorphic.
Their imaginary parts glue to a function whose pullback to a compact resolution of each irreducible component is pluriharmonic, hence constant.
Connectedness gives a single constant.
Each $h_i$ is therefore constant on the regular part of each local branch, hence locally constant by continuity at the common point.
Taking real parts gives a real coboundary.

\ref{it:infinite-order} Triviality of the $n$-th power for $n>0$ would give $nrx\in H^1(Y,\Z)$ by the exponential sequence and \ref{it:real-injective}.
By the universal coefficient theorem, $H^1(Y,\Z)=\operatorname{Hom}(H_1(Y,\Z),\Z)$, so $x$ takes a nonzero integral value on some cycle.
Evaluating $nrx$ on this cycle contradicts the irrationality of $r$.
\end{proof}

\subsection{First cohomology of the fibers}\label{subsec:first-cohomology}

\Cref{lem:sections,lem:direct-image,lem:components} describe $R^1f_*\Z$, $R^1f_*\cO_X$ and the number of components of the fibers.

\begin{lemma}\label{lem:sections}
Let $f\colon X\to\PP^1$ be a fibration of a threefold $X$.
Then the following hold.
\begin{enumerate}
\item\label{it:fibre-restriction} Let $c\in\PP^1$, let $\Delta$ be a small disk around $c$ as in \cref{subsec:notation}, and let $F\subset X_\Delta$ be a smooth fiber.
Then the restriction $H^1(X_\Delta,\Q)\to H^1(F,\Q)$ is injective.
\item\label{it:nowhere-zero} Suppose that $b_1(X)=b_2(X)=0$.
Then there is a section $\gamma\in H^0(\PP^1,R^1f_*\Z)$ whose value $\gamma_c\in H^1(X_c,\Z)$ is nonzero for every $c\in\PP^1$.
The image $\beta\in H^0(\PP^1,R^1f_*\cO_X)=H^1(X,\cO_X)$ of $\gamma$ satisfies $\beta|_{X_c}=\iota(\gamma_c)\ne0$ in $H^1(X_c,\cO_{X_c})$ for every $c\in\PP^1$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:fibre-restriction} Suppose that $x\in H^1(X_\Delta,\Q)$ vanishes on $F$.
If $F=X_c$, then $x=0$ since $F$ is a deformation retract of $X_\Delta$ by \cref{subsec:tools}.
Otherwise, $F\subset X_\Delta^*$.
The sequence $\pi_1(F)\to\pi_1(X_\Delta^*)\to\pi_1(\Delta^*)\to1$ is exact.
Hence there is a $k\in\Q$ such that the restriction of $x$ to $X_\Delta^*$ is $k$ times the pullback of a generator of $H^1(\Delta^*,\Z)$.
Near a general point of the support of $X_c$, there are a local equation $h$ of the support and an integer $m\ge1$ with $t=h^m$.
A small circle around $\{h=0\}$ bounds a disk in $X_\Delta$, and its image winds $m$ times around the center of $\Delta$.
So $km=0$, and hence $k=0$.
The map $\pi_1(X_\Delta^*)\to\pi_1(X_\Delta)$ is surjective, because $X_\Delta^*$ is the complement of a proper analytic subset of a connected manifold.
Therefore $x=0$.

\ref{it:nowhere-zero} The group $H^1(X,\Z)$ is zero and $H^2(X,\Z)$ is finite.
Since the fibers are connected, $f_*\Z=\Z$.
Thus the Leray spectral sequence gives an exact sequence
\[
0\to H^0(\PP^1,R^1f_*\Z)\to H^2(\PP^1,\Z)\to H^2(X,\Z).
\]
Since $H^2(\PP^1,\Z)=\Z$ and $H^2(X,\Z)$ is finite, $R^1f_*\Z$ has a nonzero section $\gamma$.
By the tube retractions in \cref{subsec:tools}, the stalk of $R^1f_*\Z$ at $c$ is the torsion-free group $H^1(X_c,\Z)$.
Suppose that $\gamma_c=0$ for some $c$.
Then $\gamma$ vanishes near $c$, and hence on the connected set $B$ of regular values, over which $R^1f_*\Z$ is a local system.
By \ref{it:fibre-restriction}, $\gamma$ also vanishes at the critical values, a contradiction.

We have $f_*\cO_X=\cO_{\PP^1}$ and $H^1(\PP^1,\cO_{\PP^1})=H^2(\PP^1,\cO_{\PP^1})=0$, so $H^1(X,\cO_X)=H^0(\PP^1,R^1f_*\cO_X)$.
The equality $\beta|_{X_c}=\iota(\gamma_c)$ holds because $\iota$ is compatible with restriction.
The class $\iota(\gamma_c)$ is nonzero by \cref{lem:real-classes}\ref{it:real-injective}, applied to $X_c$.
\end{proof}

\begin{lemma}\label{lem:direct-image}
Let $f\colon X\to\PP^1$ be a fibration of a threefold $X$.
Then $R^1f_*\cO_X$ is locally free.
\end{lemma}

\begin{proof}
It suffices to show that $R^1f_*\cO_X$ is torsion-free.
A torsion class defines a family of line bundles given by divisors supported in one fiber, and only countably many line bundles arise from such divisors.

On a small disk $\Delta$ about $c$, let $\xi\in H^1(X_\Delta,\cO)=H^0(\Delta,R^1f_*\cO_X)$ be killed by a power of $t$.
Then $\xi$ vanishes over $\Delta^*$, so $L_z=\exp(2\pi iz\xi)$ is trivial there for every $z\in\C$.
The coherent torsion-free sheaf $f_*L_z$ has rank one, hence is free on $\Delta$.
Its generator has no zeros over $\Delta^*$, so $L_z$ comes from a divisor supported on $X_c$.

There are countably many such divisors, and $H^1(X_\Delta,\Z)$ is countable.
Indeed, by transversality, $H_1(X_\Delta,\Z)$ is a quotient of the finitely generated first homology of the bundle $X_\Delta^*\to\Delta^*$ with compact fiber.
By the exponential sequence, all $z\xi$ lie in a countable union of cosets of $\iota(H^1(X_\Delta,\Z))$.
Thus $z\xi$ takes only countably many values, forcing $\xi=0$.
\end{proof}

The component count in \cref{lem:components} appears in \cite[Section~10.5, pp.~90--91]{AC26}.
\begin{lemma}\label{lem:components}
Let $f\colon X\to\PP^1$ be a fibration of a threefold $X$ with $b_1(X)=b_2(X)=0$, and let $F$ be a smooth fiber.
Let $\Sigma\subset\PP^1$ be a finite nonempty set that contains the critical values, and let $k_\Sigma$ be the number of irreducible components of $f^{-1}(\Sigma)$.
Then
\[
k_\Sigma=|\Sigma|-1+\dim H^1(F,\Q)^{\pi_1(\PP^1\setminus\Sigma)}.
\]
\end{lemma}

\begin{proof}
We compute $b_1(X\setminus f^{-1}(\Sigma))$ in two ways.
Put $S=f^{-1}(\Sigma)$ with its reduced structure, and let $S'$ be its singular locus, of real dimension at most two.
Analytic sets are locally contractible, so duality \cite[Theorem~3.44]{Ha02} gives $H_i(X,X\setminus S')\cong H^{6-i}(S')=0$ for $i\le3$.
The exact sequence of the triple gives $H_2(X\setminus S',X\setminus S)\cong H_2(X,X\setminus S)$.
By the Thom isomorphism for the closed submanifold $S\setminus S'$, the left side is free on small transverse disks at smooth points of $S$, one for each irreducible component.
So these disks form a basis of $H_2(X,X\setminus S;\Q)$, and $k_\Sigma$ is its dimension.
This argument holds with integral coefficients as well.
Since $H_2(X,\Q)=H_1(X,\Q)=0$, the pair sequence shows that the boundary circles of the disks, called \emph{meridians}, form a basis of $H_1(X\setminus S,\Q)$.
The regular locus of an irreducible component is connected, so all positively oriented meridians of this component are homologous in $X\setminus S$.
If moreover $H_1(X,\Z)=0$, they form a basis of $H_1(X\setminus S,\Z)$, because the finite group $H_2(X,\Z)$ maps to zero in a free group.

The base $\PP^1\setminus\Sigma$ has the homotopy type of a graph with first Betti number $|\Sigma|-1$.
Its cohomology with values in a local system therefore vanishes in degree two.
Thus the Leray spectral sequence for the bundle with connected fiber $F$ gives
\[
b_1(X\setminus f^{-1}(\Sigma))=|\Sigma|-1+\dim H^1(F,\Q)^{\pi_1(\PP^1\setminus\Sigma)},
\]
since sections of the first cohomology local system are monodromy invariants.
\end{proof}

\subsection{The Euler number and linear systems}\label{subsec:euler}

\Cref{lem:euler} applies vanishing on the full fibers to two bundles related by duality.
It strengthens the one-sided Euler number argument of \cite[Proposition~6]{Hex161}.

\begin{lemma}\label{lem:euler}
Let $f\colon X\to\PP^1$ be a fibration of a threefold with $b_2(X)=0$, let $V$ be a holomorphic vector bundle on $X$ and put $V'=V^\vee\otimes K_X$.
For each $W\in\{V,V'\}$, suppose there is an $L_W\in\Pic^0(X)$ with
\begin{equation}\label{eq:fibre-vanishing}
H^0\bigl(X_c,(W\otimes L_W)|_{X_c}\bigr)=0\qquad\text{for every }c\in\PP^1.
\end{equation}
For general $u\in H^1(X,\cO_X)$, put $L=\exp(2\pi iu)$.
Then for all $j$ and $c$,
\[
 H^j\bigl(X_c,(V\otimes L)|_{X_c}\bigr)=0,\qquad
 R^jf_*(V\otimes L)=0,\qquad H^j(X,V\otimes L)=0 .
\]
In particular, the hypothesis for $V=T_X$ implies $e(X)=0$.
\end{lemma}

\begin{proof}
Exponentiating linear combinations of cocycles representing a basis gives a holomorphic family of twists over $A=H^1(X,\cO_X)$.
The locus in $A\times\PP^1$ where $V\otimes L$ has a nonzero section on $X_c$ is closed analytic by duality and top-degree base change as in \cref{subsec:tools}.
Indeed, the dualizing sheaf of $X_c$ is $K_X|_{X_c}$ by adjunction, so this locus is the support of the second direct image for $V'\otimes L^{-1}$.
Its projection to $A$ is proper and has analytic image by the proper mapping theorem \cite[Chapter~II, Theorem~8.8]{De12}.
By \eqref{eq:fibre-vanishing}, the image misses at least one point.
The same argument applies to $V'\otimes L^{-1}$, since inversion corresponds to $u\mapsto-u$.
Outside the union of these two proper analytic subsets, the fiber cohomology of $V\otimes L$ vanishes in degrees zero and two.

Write $U=V\otimes L$.
Since $c_1(\cO_X(X_c))=0$ rationally, Riemann--Roch gives
\[
 \chi(X_c,U|_{X_c})=\chi(X,U)-\chi(X,U(-X_c))=0 .
\]
This gives vanishing in degree one as well.
Base change over the curve and the Leray spectral sequence give the remaining vanishings.
For $V=T_X$, the groups $H^2(X,\Q)$ and $H^4(X,\Q)$ both vanish.
Thus Riemann--Roch and Gauss--Bonnet give $0=\chi(X,T_X\otimes L)=\tfrac12\int_Xc_3(X)=\tfrac12 e(X)$.
\end{proof}

\begin{lemma}\label{lem:linear-systems}
Let $f\colon X\to\PP^1$ be a fibration of a threefold $X$ with $a(X)=1$, and let $L$ be a line bundle on $X$.
Then $h^0(X_c,L|_{X_c})\ge2$ holds for only finitely many regular values $c$.
\end{lemma}

\begin{proof}
By base change, $h^0(X_c,L|_{X_c})$ equals the rank of $f_*L$ off a finite set.
Suppose the rank is at least two.
For large $n$, global generation of $f_*L\otimes\cO(n)$ gives sections $s_1,s_2$ of $L\otimes f^*\cO(n)$ independent on a general fiber.
Their ratio is algebraic over $f^*\C(\PP^1)$ since $a(X)=1$.
On a general fiber, the coefficients of a nontrivial polynomial relation for this ratio specialize to constants without all vanishing.
Thus the ratio takes only finitely many values there and is constant by connectedness, contradicting independence.
\end{proof}
\section{The smooth fibers of the algebraic reduction}\label{sec:reduction}

Under the hypotheses of \cref{thm:main}, all smooth fibers of the algebraic reduction belong to one class in \cref{tab:surfaces}.

\subsection{Reduction to a fibration}\label{subsec:reduction}

We show that, if $b_2(X)=0$, $e(X)>0$ and $a(X)>0$, then the algebraic reduction is a fibration over $\PP^1$.

Campana, Demailly and Peternell use the following lemma without proof \cite[proof of Corollary~2.3]{CDP20}, and Honda and Viaclovsky prove it \cite[Proposition~2.3]{HV26}.
We include a short argument.
\begin{lemma}\label{lem:dimension-two}
Let $X$ be a threefold with $a(X)=2$.
Then there is a non-holomorphic meromorphic map from $X$ onto $\PP^1$.
\end{lemma}

\begin{proof}
Choose two algebraically independent meromorphic functions $h_1,h_2$ on $X$.
If either fails to define a holomorphic map to $\PP^1$, it gives the desired map.
Assume both are holomorphic as maps to $\PP^1$.
Their image is algebraic by the proper mapping theorem and Chow's theorem \cite[Chapter~II, Theorems~8.8 and~8.10]{De12}.
Algebraic independence therefore makes the pair surjective.
By Sard's theorem, choose an affine regular value $(a,b)$.
The functions $h_1-a,h_2-b$ are part of a coordinate system at a point above it.
Their ratio takes every value arbitrarily near that point and has no holomorphic extension to it as a map to the projective line.
\end{proof}

\begin{lemma}\label{lem:reduction-curve}
Let $X$ be a threefold with $b_1(X)=0$ and $a(X)=1$ whose algebraic reduction is a holomorphic map $f\colon X\to C$ onto a smooth curve.
Then $C\cong\PP^1$, and the fibers of $f$ are connected.
\end{lemma}

\begin{proof}
The general fibers are connected by the definition of algebraic reduction.
If a fiber were disconnected, disjoint open neighborhoods of the two parts would together contain all nearby fibers by properness.
Both neighborhoods meet every sufficiently near fiber since a nonconstant holomorphic map to a curve is open.
This contradicts connectedness of the general fibers.
The map $H^1(C,\Q)\to H^1(X,\Q)=0$ is injective, because $f$ is surjective with connected fibers.
Therefore $C\cong\PP^1$.
\end{proof}

\begin{proposition}\label{prop:holomorphic}
Let $X$ be a threefold with $b_2(X)=0$, $e(X)>0$ and $a(X)>0$.
Then $b_1(X)=b_3(X)=0$, $e(X)=2$ and $a(X)=1$, and the algebraic reduction of $X$ is a fibration $f\colon X\to\PP^1$.
\end{proposition}

\begin{proof}
By Poincar\'e duality, $e(X)=2-2b_1(X)-b_3(X)$.
The number $b_3(X)$ is even, because the intersection form on $H^3(X,\Q)$ is alternating and nondegenerate.
Since $e(X)>0$, we get $b_1(X)=b_3(X)=0$ and $e(X)=2$.

By \cref{fact:moishezon}, $a(X)\ne3$.
If $a(X)=2$, then \cref{lem:dimension-two,fact:nonholomorphic} give $e(X)=0$, a contradiction.
Thus $a(X)=1$ and every meromorphic function defines a holomorphic map to $\PP^1$ by \cref{fact:nonholomorphic}.
Take the Stein factorization $X\xrightarrow{f} C\to\PP^1$ of one nonconstant such map $h$.
Here $C$ is a smooth compact curve and $f$ has connected fibers.
For any meromorphic function $g$, algebraic dependence puts the image of $(h,g)$ on an irreducible algebraic curve finite over the first factor.
Thus $g$ is constant on each fiber of $f$ and descends in local target coordinates by $f_*\cO_X=\cO_C$.
This makes $f$ an algebraic reduction.
The remaining claims follow from \cref{lem:reduction-curve}.
\end{proof}

\subsection{The classes of smooth fibers}\label{subsec:classes}

We now determine the smooth fibers, first for very general $c\in B$ and then for every $c\in B$.

\begin{proposition}\label{prop:list}
Let $f\colon X\to\PP^1$ be a fibration of a threefold $X$ with $b_2(X)=0$ and $a(X)=1$.
Let $B$ be the set of regular values of $f$.
Then the following hold.
\begin{enumerate}
\item\label{it:fibre-numbers} Every smooth fiber $F$ is a minimal surface with $c_1(K_F)=0$ in $H^2(F,\Q)$ and $e(F)=0$.
\item\label{it:fibre-list} For very general $c\in B$, the fiber $X_c$ belongs to one of the six classes in \cref{tab:surfaces}.
\end{enumerate}
\end{proposition}

\begin{proof}
\ref{it:fibre-numbers} The normal bundle of $F$ is trivial, so $K_F=K_X|_F$ and $c_2(F)=c_2(X)|_F$.
Both $c_1(K_F)$ and $c_2(F)$ vanish in rational cohomology because $H^2(X,\Q)=H^4(X,\Q)=0$.
A smooth rational curve of self-intersection $-1$ in $F$ would have intersection number $-1$ with $K_F$, so $F$ is minimal.

\ref{it:fibre-list} For every $m\ge1$, \cref{lem:linear-systems} applied to $K_X^m$ gives $h^0(X_c,K_{X_c}^m)\le1$ for very general $c\in B$.
So $\kappa(X_c)\le0$ for very general $c\in B$.
Let $F$ be a smooth fiber with $\kappa(F)\le0$.
We use the classification in \cref{subsec:surfaces}.

If $\kappa(F)=0$, then $F$ is not a K3 or Enriques surface, because these have Euler numbers $24$ and $12$ \cite[Theorem~2.2, p.~843]{Pe21}.
So $F$ is a torus, a bielliptic surface or a Kodaira surface.

Let $\kappa(F)=-\infty$.
A minimal rational or ruled surface contains a line of $\PP^2$ or a fiber of a ruling, and this curve has negative intersection number with the canonical bundle.
This is impossible by \ref{it:fibre-numbers}, so $F$ is of class VII.
Then $b_1(F)=1$, and $e(F)=0$ gives $b_2(F)=0$.
By \cref{fact:class-vii}, $F$ is a Hopf surface or an Inoue surface.
\end{proof}

To pass to all smooth fibers, we use that they are diffeomorphic by Ehresmann's theorem \cite[Proposition, p.~154]{Ehr}.
For minimal surfaces with $b_1=1$ and $b_2=0$, the fundamental group distinguishes Hopf, secondary Kodaira and Inoue surfaces and surfaces with $\kappa=1$.
We say that a group has a property \emph{virtually} if a subgroup of finite index has it.

\begin{lemma}\label{lem:fundamental-groups}
Let $S$ be a minimal surface with $b_1(S)=1$ and $b_2(S)=0$.
Then exactly one of the following holds.
\begin{enumerate}
\item\label{it:group-hopf} The surface $S$ is a Hopf surface, and $\pi_1(S)$ is virtually cyclic.
\item\label{it:group-kodaira} The surface $S$ is a secondary Kodaira surface, and $\pi_1(S)$ is virtually nilpotent but not virtually cyclic.
\item\label{it:group-inoue} The surface $S$ is an Inoue surface, and $\pi_1(S)$ is solvable but not virtually nilpotent.
\item\label{it:group-elliptic} The surface $S$ has $\kappa(S)=1$, and $\pi_1(S)$ is not virtually solvable.
\end{enumerate}
\end{lemma}

\begin{proof}
We use the classification in \cref{subsec:surfaces} and distinguish the four cases by the properties of finite-index subgroups of $\pi_1(S)$.
Rational, ruled and projective surfaces have even $b_1$, so $S$ is not one of them, and $\kappa(S)\ne2$.
If $\kappa(S)=-\infty$, then $S$ is of class VII, and it is a Hopf surface or an Inoue surface by \cref{fact:class-vii}.
If $\kappa(S)=0$, then $S$ is a secondary Kodaira surface, because $b_1(S)=1$.

\ref{it:group-hopf} The fundamental group of a Hopf surface has an infinite cyclic subgroup of finite index.

\ref{it:group-kodaira} The surface $S$ has a finite unramified cover $\widehat S$ that is a primary Kodaira surface.
Since $\widehat S$ is a principal bundle over an elliptic curve with an elliptic curve as fiber, $\pi_1(\widehat S)$ is a central extension of $\Z^2$ by $\Z^2$.
So $\pi_1(\widehat S)$ is nilpotent.
If $\pi_1(S)$ were virtually cyclic, then its subgroup $\pi_1(\widehat S)$ would be virtually cyclic, and hence $b_1(\widehat S)\le1$.
This contradicts $b_1(\widehat S)=3$.

\ref{it:group-inoue} Let $\Gamma$ and $\nu>1$ be as in \cref{fact:inoue}\ref{it:inoue-group}.
Since $\Gamma$ is nilpotent and $\pi_1(S)/\Gamma\cong\Z$, the group $\pi_1(S)$ is solvable.
Let $\Pi$ be a subgroup of finite index in $\pi_1(S)$.
Fix a generator of $\pi_1(S)/\Gamma$ that acts with eigenvalue $\nu$.
The group $\Pi$ contains an element that maps to $d$ times this generator for some $d>0$.
Let $T$ be its action by conjugation on $(\Pi\cap\Gamma)^{\mathrm{ab}}\otimes\Q$.
The natural map to $\Gamma^{\mathrm{ab}}\otimes\Q$ is surjective since $\Pi\cap\Gamma$ has finite index in $\Gamma$.
On the quotient, $T$ has the eigenvalue $\nu^d>1$.
On the abelianization, $T-I$ takes the class of an element to the class of its commutator with the chosen lift.
If $\Pi$ were nilpotent, sufficiently long iterated commutators would vanish and $T$ would be unipotent.
So $\Pi$ is not nilpotent.

\ref{it:group-elliptic} Let $\kappa(S)=1$, and let $g\colon S\to C$ be an elliptic fibration.
It is relatively minimal, because $S$ is minimal.
Since $e(S)=0$, \cref{fact:elliptic-fibres} shows that $\chi(\cO_S)=0$ and that every critical fiber is a multiple of a smooth elliptic curve.
Let $k_1,\dots,k_l$ be the multiplicities of the multiple fibers.
By \cref{fact:elliptic-fibres}, a positive power $K_S^n$ is the pullback of a line bundle on $C$ of degree
\[
n\Bigl(\deg K_C+\sum_{i=1}^l\Bigl(1-\frac1{k_i}\Bigr)\Bigr).
\]
This number is positive, since otherwise $h^0(S,K_S^{nj})\le1$ for all $j\ge1$ and $\kappa(S)\le0$.
Thus the orbifold given by $C$ and the multiplicities $k_i$ has negative Euler characteristic.
By \cite[Proposition~13.3.2 and Theorem~13.3.6, pp.~310 and~312]{Thu80}, its fundamental group $\pi_1^{\mathrm{orb}}(C)$ acts discretely and cocompactly on $\mathbb H$ by orientation-preserving isometries.

Such a group is not virtually solvable.
Indeed, any subgroup of finite index still acts cocompactly.
It contains no parabolic element, since conjugating points of arbitrarily small displacement into a fixed compact set would contradict proper discontinuity and the absence of an interior fixed point for a parabolic element.
If the subgroup were solvable, its last nontrivial derived subgroup would be abelian and normal.
The centralizer of any of its nonidentity elements preserves the fixed point of an elliptic element or the axis of a hyperbolic element.
Thus the abelian subgroup has a common center or axis.
Normality makes the distance to that point or line invariant under the whole subgroup, contradicting cocompactness.

Remove the multiple fibers from $S$ and their images from $C$.
Then $g$ induces a surjection on fundamental groups.
The map $g$ sends a small loop around a fiber of multiplicity $k_i$ to the $k_i$-th power of a loop around the corresponding point of $C$.
This power is trivial in $\pi_1^{\mathrm{orb}}(C)$.
So $g$ induces a surjection $\pi_1(S)\to\pi_1^{\mathrm{orb}}(C)$ (see \cite[(3.2)]{CS26}), and $\pi_1(S)$ is not virtually solvable.
\end{proof}

\begin{proposition}\label{prop:all-fibres}
Let $f\colon X\to\PP^1$ be a fibration of a threefold $X$ with $b_2(X)=0$ and $a(X)=1$.
Then all smooth fibers of $f$ belong to the same one of the six classes in \cref{tab:surfaces}.
\end{proposition}

\begin{proof}
By \cref{prop:list}\ref{it:fibre-list}, we can distinguish two cases.
We use semicontinuity and the first Betti number in the first case and the fundamental group in the second.

Suppose $\kappa(X_c)=0$ for uncountably many $c\in B$.
Then $K_{X_c}^{12}$ is trivial there by \cref{prop:list}\ref{it:fibre-numbers} and \cref{subsec:surfaces}.
By \cref{subsec:tools} applied to $K_X^{\pm12}$, the loci in $B$ where $K_{X_c}^{12}$ and $K_{X_c}^{-12}$, respectively, have a nonzero section are closed analytic.
Both contain this uncountable set, so both equal $B$.
On each smooth fiber, the product of nonzero sections for opposite signs is a nonzero constant by compactness and connectedness.
Thus $K_{X_c}^{12}$ is trivial and $\kappa(X_c)=0$ throughout $B$.
The four possible classes with $\kappa=e=0$ have distinct $b_1$ by \cref{tab:surfaces}, and the smooth fibers are diffeomorphic.

If the first case fails, some smooth fiber is a Hopf surface or an Inoue surface.
Every smooth fiber is minimal by \cref{prop:list}\ref{it:fibre-numbers}.
Since the smooth fibers are diffeomorphic, they have $b_1=1$, $b_2=0$ and isomorphic fundamental groups.
Thus \cref{lem:fundamental-groups} gives the same class throughout.
\end{proof}
\section{Inoue surfaces}\label{sec:inoue}

Suppose all smooth fibers of the fibration $f\colon X\to\PP^1$ in \cref{prop:inoue} are Inoue surfaces.
The upper half plane in their universal covers gives a closed one-form on the union of these fibers.
We show that its class extends to $X$.

\begin{proposition}\label{prop:inoue}
Let $f\colon X\to\PP^1$ be a fibration of a threefold $X$ with $b_1(X)=b_2(X)=0$ and $a(X)=1$.
Then no smooth fiber of $f$ is an Inoue surface.
\end{proposition}

\subsection{A closed one-form on the smooth fibers}\label{subsec:one-form}

We construct the one-form near each smooth fiber and show that the local forms agree.

\begin{lemma}\label{lem:affine-structure}
Let $f\colon X\to\PP^1$ be a fibration of a threefold $X$ such that every smooth fiber of $f$ is an Inoue surface.
Let $B\subset\PP^1$ be the set of regular values and $X_B=f^{-1}(B)$ the union of the smooth fibers.
Then there are an open covering $(U_i)$ of $X_B$ and holomorphic functions $w_i\colon U_i\to\mathbb H$ with the following properties.
\begin{enumerate}
\item\label{it:affine-transition} Locally on $U_i\cap U_j$, we have $w_i=\lambda w_j+\mu$ with real constants $\lambda>0$ and $\mu$.
\item\label{it:affine-form} The forms $d\log\operatorname{Im}w_i$ define a closed real one-form $\theta$ on $X_B$, and $\theta$ has a nonzero period on every smooth fiber.
\end{enumerate}
\end{lemma}

\begin{proof}
The functions $w_i$ are local branches of the coordinate of $\mathbb H$ in the universal covers of the fibers.
By \cref{fact:inoue}\ref{it:inoue-rigid}, \ref{it:inoue-family} and \cref{fact:rigidity}, each $c_0\in B$ has a disk neighborhood $\Delta$ over which the family is a product or a pullback of the $S^{(+)}_{N,p,q,r;u}$ family by a holomorphic map $\Delta\to\C$.
Thus the universal cover of $X_\Delta$ is $\mathbb H\times\C\times\Delta$.
By \cref{fact:inoue}\ref{it:inoue-affine}, \ref{it:inoue-family}, deck transformations act on the first coordinate $w$ by real affine maps preserving $\mathbb H$ and independent of the parameter.

\ref{it:affine-transition} Over a disk $\Delta'$ in an overlap, lift the identity to an isomorphism of the two covers.
For fixed $w$ and $c\in\Delta'$, the first component is constant on $\C$ by Liouville's theorem.
Applying this also to the inverse gives $w'=h_c(w)$ with $h_c$ an automorphism of $\mathbb H$ depending holomorphically on $c$.
It conjugates the two affine groups, each with unique common boundary fixed point $\infty$ because each contains a nonzero translation.
Thus $h_c(w)=\lambda(c)w+\mu(c)$ with $\lambda(c)>0$ and $\mu(c)$ real.
The coefficients are holomorphic and real-valued, hence constant.

\ref{it:affine-form} These transitions preserve $d\log\operatorname{Im}w$, giving a closed real form $\theta$ on $X_B$.
Over each disk, a deck transformation acting by $w\mapsto\nu w$ gives the period $\log\nu\ne0$ on every fiber.
\end{proof}

\subsection{Periods on meridians}\label{subsec:meridians}

We use the Schwarz--Pick inequality to show that $\theta$ has period zero on every meridian of the critical fibers.

\begin{proof}[Proof of \cref{prop:inoue}]
Suppose that some smooth fiber is an Inoue surface.
By \cref{prop:all-fibres}, all smooth fibers are Inoue surfaces, so \cref{lem:affine-structure} applies.
Let $X_B$ and $\theta$ be as in \cref{lem:affine-structure}, and let $D=X\setminus X_B$, with its reduced structure.
Let $\epsilon$ be a holomorphic map from the unit disk to $X$ that maps the center to a smooth point of $D$, is transverse to $D$ there, and maps the punctured disk into $X_B$.
The universal cover of the punctured disk is $\mathbb H$, with coordinate $\tau$ and covering map $\tau\mapsto e^{2\pi i\tau}$.
By \cref{lem:affine-structure}\ref{it:affine-transition}, analytic continuation of the functions $w_i\circ\epsilon$ gives a holomorphic map $W\colon\mathbb H\to\mathbb H$ with
\[
W(\tau+1)=\lambda W(\tau)+\mu,\qquad\lambda>0,\quad\mu\in\R.
\]
The period of $\theta$ on the meridian of $D$ defined by $\epsilon$ is $\log\lambda$.

Let $d_{\mathbb H}$ be the distance of the Poincar\'e metric $|dw|/\operatorname{Im}w$.
The differential of $\log\operatorname{Im}w$ has norm one in this metric.
Applying the Schwarz--Pick inequality to $W$ gives
\[
|\log\lambda|\le d_{\mathbb H}\bigl(W(\tau),W(\tau+1)\bigr)\le d_{\mathbb H}(\tau,\tau+1)\le\frac1{\operatorname{Im}\tau}
\]
for every $\tau\in\mathbb H$.
Letting $\operatorname{Im}\tau\to\infty$, we get $\lambda=1$, so $\theta$ has period zero on every meridian of $D$.

The map $H_1(X_B,\R)\to H_1(X,\R)$ is surjective, and its kernel is generated by the meridians of the components of $D$.
Indeed, loops and bounding chains can be moved off the singular locus, of real codimension at least four, and made transverse to the smooth part.
Removing small disks around the intersection points of a bounding chain with $D$ leaves precisely a relation with meridians in $X_B$.
Hence the class of $\theta$ is the restriction of a class in $H^1(X,\R)$.
This class is nonzero, because $\theta$ has a nonzero period on a smooth fiber.
This contradicts $b_1(X)=0$.
\end{proof}
\section{Kodaira surfaces}\label{sec:kodaira}

We normalize the periods of the elliptic curves in a Kodaira surface.
This gives an obstruction to extending certain cohomology classes from a smooth fiber to $X$.

\begin{proposition}\label{prop:kodaira}
Let $X$ be a threefold with $b_1(X)=b_2(X)=0$ and $a(X)=1$, and suppose its algebraic reduction $f\colon X\to\PP^1$ is holomorphic.
No smooth fiber is a primary or secondary Kodaira surface.
\end{proposition}

The period argument and use of the integral class follow the strategy of \cite[Propositions~6.9--6.10]{Hex159}.

\subsection{The bundle structure of a primary Kodaira surface}\label{subsec:kodaira-structure}

Let $P$ be a primary Kodaira surface.
By \cref{subsec:surfaces}, there are elliptic curves $E$ and $T$, a holomorphic action of $T$ on $P$ and a map $p\colon P\to E$ that make $P$ a topologically nontrivial principal bundle.
For $y\in P$, the orbit map $o_y\colon T\to P$ is an isomorphism onto the fiber of $p$ through $y$.
Two orbit maps onto the same fiber differ by a translation of $T$, and translations induce the identity on $H_1(T,\Z)$.
We therefore identify the first homology of every fiber of $p$ with $H_1(T,\Z)=\pi_1(T)$.

\begin{lemma}\label{lem:kodaira-structure}
Let $P$ be a primary Kodaira surface, and let $p\colon P\to E$ be a topologically nontrivial principal bundle over an elliptic curve $E$ whose structure group is an elliptic curve $T$.
Identify the first homology of the fibers of $p$ with $H_1(T,\Z)$ by the orbit maps.
Then the following hold.
\begin{enumerate}
\item\label{it:kodaira-center} The orbit maps induce an injective homomorphism $\pi_1(T)\to\pi_1(P)$ whose image is the center of $\pi_1(P)$, and the quotient is $\pi_1(E)$.
\item\label{it:kodaira-commutator} Let $g_1,g_2\in\pi_1(P)$ map to a positively oriented basis of $\pi_1(E)=H_1(E,\Z)$.
Then the commutator $[g_1,g_2]=g_1g_2g_1^{-1}g_2^{-1}$ is the image of $d\,e$ for an integer $d>0$ and a primitive class $e\in\pi_1(T)$.
Neither $d$ nor $e$ depends on $g_1,g_2$.
\item\label{it:kodaira-dual} Let $(e,h)$ be a positively oriented basis of $H_1(T,\Z)$, and let $(e^*,h^*)$ be the dual basis of $H^1(T,\Z)$.
The image of the restriction $H^1(P,\Z)\to H^1(T,\Z)$ along an orbit map is $\Z h^*$.
The class $h^*$ does not depend on the choice of $h$.
\item\label{it:kodaira-iso} Let $P'$ be a primary Kodaira surface with data $p'\colon P'\to E'$, $T'$, $e'$ and $h'$ of the same kind, and let $\varphi\colon P\to P'$ be biholomorphic.
Then $\varphi$ maps the fibers of $p$ onto the fibers of $p'$ and induces a biholomorphic map $E\to E'$.
On the first homology of the fibers, $\varphi_*e=e'$ and $\varphi_*h=h'+ne'$ for an integer $n$, so $\varphi^*(h')^*=h^*$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{it:kodaira-center} Since $P$ is connected, any two orbit maps are homotopic.
Let $a$ be a loop in $T$ based at the origin and $b$ a loop in $P$ based at $y$.
The map $(t,u)\mapsto b(u)\cdot a(t)$ from the torus to $P$ restricts to $o_y\circ a$ and to $b$ on the two axes.
Hence the classes of $o_y\circ a$ and $b$ commute in $\pi_1(P,y)$, so the image of $\pi_1(T)$ is central.
The homotopy sequence of the bundle $p$ and $\pi_2(E)=0$ give the exact sequence
\[
1\longrightarrow\pi_1(T)\longrightarrow\pi_1(P)\longrightarrow\pi_1(E)\longrightarrow1 .
\]
We show after \ref{it:kodaira-commutator} that the center is not larger.

\ref{it:kodaira-commutator} Since $\pi_1(E)$ is abelian, every commutator lies in the central subgroup $\pi_1(T)$.
For a group whose commutators are central, the commutator is multiplicative in each argument.
It also does not change when an argument is multiplied by a central element.
Hence it defines an alternating bilinear map $\pi_1(E)\times\pi_1(E)\to\pi_1(T)$.
Two positively oriented bases of $\pi_1(E)\cong\Z^2$ differ by a matrix of determinant one, so they give the same value $[g_1,g_2]\in\pi_1(T)$.
If this value were zero, the group $\pi_1(P)$ would be abelian and an extension of $\Z^2$ by $\Z^2$, hence $b_1(P)=4$.
This contradicts $b_1(P)=3$ in \cref{tab:surfaces}.
Since $\pi_1(T)\cong\Z^2$ is torsion-free, $[g_1,g_2]=d\,e$ with unique $d>0$ and primitive $e$.

Let $g\in\pi_1(P)$ be central with image $n_1\bar g_1+n_2\bar g_2$ in $\pi_1(E)$, where $\bar g_i$ is the image of $g_i$.
The commutators of $g$ with $g_2$ and with $g_1$ are $n_1d\,e$ and $-n_2d\,e$.
Both vanish, so $n_1=n_2=0$ and $g\in\pi_1(T)$.
This completes \ref{it:kodaira-center}.

\ref{it:kodaira-dual} By bilinearity, the commutator subgroup of $\pi_1(P)$ is $\Z\,d\,e$.
A homomorphism $\pi_1(P)\to\Z$ vanishes on $d\,e$, hence on $e$, so its restriction to $\pi_1(T)$ is a multiple of $h^*$.
Conversely, the quotient of $\pi_1(P)$ by $\Z e$ is abelian and an extension of $\Z^2$ by $\Z h$.
Such an extension splits, so some homomorphism $\pi_1(P)\to\Z$ takes the value one on $h$.
Every $h_1$ for which $(e,h_1)$ is a positively oriented basis has the form $h+ne$, and $h^*$ takes the values $0$ on $e$ and $1$ on $h+ne$.
So $h^*$ is the same for $h_1$.

\ref{it:kodaira-iso} By \cref{subsec:surfaces}, $h^0(\Omega^1_P)=1$.
Since $p^*$ is injective on holomorphic one-forms, every holomorphic one-form on $P$ is $p^*\theta$ for a holomorphic one-form $\theta$ on $E$, and the same holds on $P'$.
Let $\theta'$ be a nonzero holomorphic one-form on $E'$.
The form $\varphi^*(p')^*\theta'$ is a multiple of $p^*\theta$, so it vanishes on every fiber $T_1$ of $p$.
Thus the map $p'\circ\varphi$ from $T_1$ to $E'$ has zero differential and is constant.
So $\varphi$ maps each fiber of $p$ into a fiber of $p'$, and $\varphi^{-1}$ maps each fiber of $p'$ into a fiber of $p$.
The induced bijection $\varphi_E\colon E\to E'$ is holomorphic with holomorphic inverse, because $p$ and $p'$ have local holomorphic sections.

The isomorphism $\varphi_*$ of fundamental groups maps $\pi_1(T)$ onto $\pi_1(T')$, since both are the centers.
The biholomorphic map $\varphi_E$ preserves the orientation, so $\varphi_*g_1,\varphi_*g_2$ map to a positively oriented basis of $\pi_1(E')$.
By \ref{it:kodaira-commutator} for $P'$, $\varphi_*(d\,e)=d'e'$, and hence $d=d'$ and $\varphi_*e=e'$.
The restriction of $\varphi$ to a fiber is biholomorphic, so $(\varphi_*e,\varphi_*h)=(e',\varphi_*h)$ is positively oriented.
Hence $\varphi_*h=h'+ne'$, and $(h')^*\circ\varphi_*$ takes the values $0$ on $e$ and $1$ on $h$.
\end{proof}

We keep $e$, $h$ and $h^*$ as in \cref{lem:kodaira-structure}.
For a nonzero holomorphic one-form $\alpha$ on a fiber of $p$, the \emph{period ratio} of $P$ is
\[
\tau=\int_h\alpha\Big/\int_e\alpha .
\]
It has positive imaginary part because $(e,h)$ is positively oriented.
It is the same for all fibers, because the orbit maps identify every fiber with $T$ compatibly with $e$ and $h$.
Replacing $h$ by $h+ne$ replaces $\tau$ by $\tau+n$.
By \cref{lem:kodaira-structure}\ref{it:kodaira-iso}, the class of $\tau$ modulo $\Z$ is the same for biholomorphic primary Kodaira surfaces.
For the form $\alpha$ with $\int_e\alpha=1$, the class of $\alpha$ in $H^1(T,\C)$ is $e^*+\tau h^*$.
By \cref{subsec:tools}, $\iota$ vanishes on this class, so
\begin{equation}\label{eq:kodaira-relation}
\iota(e^*)+\tau\,\iota(h^*)=0\qquad\text{in }H^1(T,\cO_T).
\end{equation}
The class $\iota(h^*)$ spans the line $H^1(T,\cO_T)$ by \cref{lem:real-classes}\ref{it:real-injective}.

Let $\theta$ be a nonzero holomorphic one-form on $E$ and $\Omega$ a holomorphic two-form on $P$.
For a local holomorphic vector field $\xi$ on $P$ with $(p^*\theta)(\xi)=1$, contracting the three-form $p^*\theta\wedge\Omega=0$ with $\xi$ gives
\begin{equation}\label{eq:kodaira-quotient}
\Omega=p^*\theta\wedge\iota_\xi\Omega .
\end{equation}
Two choices of $\xi$ differ by a field tangent to the fibers of $p$.
The restriction of $\iota_\xi\Omega$ to a fiber of $p$ is therefore independent of $\xi$.
We write $\Omega/p^*\theta$ for this holomorphic one-form on the fibers of $p$.
It is nonzero on each fiber when $\Omega\ne0$, because $K_P$ is trivial and $\Omega$ then has no zeros.

\subsection{Periods in a family}\label{subsec:kodaira-family}

We show that the normalized periods and the normalized two-form vary holomorphically.

\begin{lemma}\label{lem:kodaira-family}
Let $g\colon\mathcal P\to\Delta$ be a proper holomorphic submersion onto a disk such that every fiber $P_c$ is a primary Kodaira surface, and let $c_0\in\Delta$.
For each $c$, let $p_c\colon P_c\to E_c$ be a principal bundle as in \cref{lem:kodaira-structure}.
Identify $\pi_1(P_c)$ with $\pi_1(\mathcal P)$ and $H_1(P_c,\Z)$ with $H_1(\mathcal P,\Z)$ by the inclusion.
After $\Delta$ is replaced by a smaller disk about $c_0$, the following hold.
\begin{enumerate}
\item\label{it:family-classes} The class $e$ of \cref{lem:kodaira-structure}\ref{it:kodaira-commutator} for $P_c$ is one element of the center of $\pi_1(\mathcal P)$ for all $c$.
There is an element $h$ of this center such that $(e,h)$ is a positively oriented basis of the first homology of the fibers of $p_c$ for all $c$.
\item\label{it:family-base} Let $a_1,a_2\in H_1(\mathcal P,\Z)$ have images in $H_1(E_{c_0},\Z)$ that form a positively oriented basis.
Then their images in $H_1(E_c,\Z)$ form a positively oriented basis for all $c$.
If $\theta_c$ is the holomorphic one-form on $E_c$ with $\int_{a_1}p_c^*\theta_c=1$, then $c\mapsto\int_{a_2}p_c^*\theta_c$ is holomorphic.
\item\label{it:family-ratio} The period ratio $\tau(c)$ of $P_c$ with respect to $(e,h)$ is holomorphic in $c$.
\item\label{it:family-form} There is a holomorphic section $\sigma$ of the relative canonical bundle $K_{\mathcal P/\Delta}$ whose restriction $\sigma_c$ to each $P_c$ has the following property.
The one-form $\sigma_c/p_c^*\theta_c$ on the fibers of $p_c$ has integral one over $e$.
\end{enumerate}
\end{lemma}

\begin{proof}
The proof constructs the maps $p_c$ simultaneously by integrating a relative one-form.
By \cref{subsec:surfaces}, $h^0(\Omega^1_{P_c})=1$ and $h^0(K_{P_c})=1$ for all $c$.
By \cref{subsec:tools}, applied to the bundles $\Omega^1_{\mathcal P/\Delta}$ and $K_{\mathcal P/\Delta}$, the direct images of both are free of rank one near $c_0$ and commute with restriction to points.
Shrink $\Delta$ and let $\omega$ and $\Omega$ be generators.
Their restrictions $\omega_c$ and $\Omega_c$ are nonzero for every $c$.
As in the proof of \cref{lem:kodaira-structure}\ref{it:kodaira-iso}, $\omega_c=p_c^*\theta^0_c$ for a nonzero holomorphic one-form $\theta^0_c$ on $E_c$.
In particular, $\omega_c$ is closed and has no zeros.

\ref{it:family-classes} and \ref{it:family-base}.
By \cref{lem:kodaira-structure}\ref{it:kodaira-center}, the kernel of $\pi_1(P_c)\to\pi_1(E_c)$ is the center of $\pi_1(\mathcal P)$ for every $c$.
Hence the kernel $N$ of $H_1(P_c,\Z)\to H_1(E_c,\Z)$ is the image of this center in $H_1(\mathcal P,\Z)$, and it does not depend on $c$.
The map $a\mapsto\int_a\omega_c$ on $H_1(\mathcal P,\Z)$ factors through $H_1(E_c,\Z)$ and is injective on $H_1(\mathcal P,\Z)/N$, with image the period lattice of $\theta^0_c$.
By \cref{subsec:tools}, the functions $\nu_i(c)=\int_{a_i}\omega_c$ are holomorphic.
The classes $a_1,a_2$ form a basis of $H_1(\mathcal P,\Z)/N$, so $\nu_1(c),\nu_2(c)$ form a basis of that lattice for every $c$.
Thus $\nu_2/\nu_1$ is holomorphic and never real.
Its imaginary part is positive at $c_0$, hence everywhere.
This proves \ref{it:family-base}, because $\theta_c=\theta^0_c/\nu_1(c)$.

Lift $a_1,a_2$ to elements $g_1,g_2$ of $\pi_1(\mathcal P)$.
They map to a positively oriented basis of $\pi_1(E_c)$ for every $c$.
By \cref{lem:kodaira-structure}\ref{it:kodaira-commutator}, the element $d\,e$ for $P_c$ is their commutator, which does not depend on $c$.
This gives the first assertion of \ref{it:family-classes}.
The second is proved together with \ref{it:family-ratio}.

\ref{it:family-ratio} Let $\mathcal E$ be the quotient of $\C\times\Delta$ by the action $(n_1,n_2)\cdot(z,c)=(z+n_1\nu_1(c)+n_2\nu_2(c),c)$ of $\Z^2$.
It is a complex manifold, and its projection to $\Delta$ is a proper submersion with fibers $\C/(\Z\nu_1(c)+\Z\nu_2(c))$.
Shrink $\Delta$ such that $g$ has a holomorphic section $s_0$.
For $y\in P_c$, let $p_\Delta(y)$ be the class of $\bigl(\int_{s_0(c)}^y\omega_c,c\bigr)$, where the integral is taken along a path in $P_c$.
This defines a map $p_\Delta\colon\mathcal P\to\mathcal E$ over $\Delta$.
It is holomorphic, because locally the integral is a sum of differences of the primitives $\phi_j$ of \cref{subsec:tools} at holomorphic sections and at $y$.
On $P_c$, the integral equals $\int_{p_c(s_0(c))}^{p_c(y)}\theta^0_c$.
So $p_\Delta$ restricts on $P_c$ to $p_c$ followed by an isomorphism from $E_c$ to the fiber of $\mathcal E$.
Since $\omega_c$ has no zeros and $g$ is a submersion, $p_\Delta$ is a submersion.

Let $\mathcal T\subset\mathcal P$ be the inverse image of the zero section of $\mathcal E$.
It is a closed submanifold, and $g$ restricts to a proper submersion $\mathcal T\to\Delta$ whose fiber $T_c$ is the fiber of $p_c$ through $s_0(c)$.
For local holomorphic vector fields $\xi$ on $\mathcal P$ tangent to the fibers of $g$ with $\omega(\xi)=1$, the forms $\iota_\xi\Omega$ restrict to one holomorphic section $\alpha$ of $\Omega^1_{\mathcal T/\Delta}$.
Its restriction to $T_c$ is $\Omega_c/\omega_c$, which is nonzero.
The inclusion identifies $H_1(T_c,\Z)$ with $H_1(\mathcal T,\Z)$ and maps it isomorphically onto the center of $\pi_1(\mathcal P)$.
Choose $h$ in the center such that $(e,h)$ is a positively oriented basis of $H_1(T_{c_0},\Z)$.
By \cref{subsec:tools}, the periods $\int_e\alpha_c$ and $\int_h\alpha_c$ are holomorphic in $c$.
They are linearly independent over $\R$ for every $c$, so their quotient $\tau(c)$ is holomorphic and never real.
Its imaginary part is positive at $c_0$, hence everywhere, and $(e,h)$ is positively oriented for all $c$.

\ref{it:family-form} Put $\sigma=\Omega/\bigl(\nu_1\cdot\int_e\alpha\bigr)$, where the denominator is a holomorphic function on $\Delta$ without zeros.
Then $\sigma_c/p_c^*\theta_c=\nu_1(c)\,\sigma_c/\omega_c=\alpha_c/\int_e\alpha_c$ on $T_c$.
This form has integral one over $e$.
The integral of $\sigma_c/p_c^*\theta_c$ over $e$ on the fiber of $p_c$ through $y$ is a holomorphic function of $y\in P_c$, hence constant.
So the integral is one on every fiber of $p_c$.
\end{proof}

\subsection{The canonical covers and the fiber period}\label{subsec:kodaira-covers}

Let $X$ and $f$ be as in \cref{prop:kodaira}, and suppose that some smooth fiber is a Kodaira surface.
By \cref{lem:reduction-curve}, $f$ is a fibration.
By \cref{prop:all-fibres}, all smooth fibers $F$ are Kodaira surfaces of the same type.
Let $B$ be the set of regular values.

\emph{Local families of covers.}
For a smooth fiber $F$, the bundle $K_F=K_X|_F$ has trivial twelfth power by \cref{subsec:surfaces}.
Let $\Delta\subset B$ be a disk.
Since $h^0(F,K_F^{12})=1$ for all fibers over $\Delta$, the sheaf $f_*K_X^{12}$ is free of rank one on $\Delta$ and commutes with restriction to points, by \cref{subsec:tools}.
A generator restricts to a nonzero section of a trivial bundle on each fiber.
So it is a section $\varsigma$ of $K_X^{12}$ over $X_\Delta$ without zeros.
Let $R_\Delta$ be the set of points $\kappa$ of the total space of $K_X$ over $X_\Delta$ with $\kappa^{12}=\varsigma$.
It is a closed submanifold, and its projection to $X_\Delta$ is an unramified cover of degree twelve.
The group $\mu_{12}$ of twelfth roots of unity acts on $R_\Delta$ by multiplication, simply transitively on the fibers of the cover.

Let $\mathcal P$ be a connected component of $R_\Delta$ and $\rho\colon\mathcal P\to X_\Delta$ the projection.
Since $X_\Delta$ is a differentiable product of $F$ and $\Delta$, the cover $\rho$ is a product of a connected cover of $F$ and $\Delta$.
Thus $f\circ\rho$ is a proper submersion with connected fibers $P_c$, and $\rho\colon P_c\to X_c$ is an unramified cover of a degree $m$ that divides twelve.
The subgroup of $\mu_{12}$ that preserves $\mathcal P$ is $\mu_m$, and it acts simply transitively on the fibers of $\rho$.
The points of $\mathcal P$ define a section $\kappa$ of $\rho^*K_X$ without zeros, and a root of unity $\zeta\in\mu_m$ acts by $\zeta^*\kappa=\zeta\kappa$.
By adjunction, $K_{P_c}=\rho^*K_F$ is trivial.

We determine the direct image of $\cO_{P_c}$.
For $0\le i<m$, a local function $u$ on $P_c$ with $\zeta^*u=\zeta^iu$ for all $\zeta\in\mu_m$ gives the invariant section $u\kappa^{-i}$ of $\rho^*K_F^{-i}$.
Decomposing functions into such eigenfunctions gives
\begin{equation}\label{eq:kodaira-direct-image}
\rho_*\cO_{P_c}\cong\bigoplus_{i=0}^{m-1}K_F^{-i}.
\end{equation}

The surface $P_c$ is a primary Kodaira surface.
Indeed, a surface with trivial canonical bundle is minimal, since the canonical bundle has degree $-1$ on a smooth rational curve of self-intersection $-1$, and all its plurigenera are one.
By \cref{subsec:surfaces}, it is a torus, a K3 surface or a primary Kodaira surface.
Tori and K3 surfaces are K\"ahler \cite[Theorem~2.2, p.~843]{Pe21}.
If $P_c$ had a K\"ahler form, the sum of its translates under $\mu_m$ would be an invariant K\"ahler form and would descend to $F$.
This is impossible, because $b_1(F)$ is odd by \cref{tab:surfaces} and the first Betti number of a compact K\"ahler manifold is even.

Any two covers $P_c$ and $P'_c$ of the same fiber $F$ obtained in this way, from disks $\Delta,\Delta'$, generators $\varsigma,\varsigma'$ and components, are isomorphic over $F$.
Indeed, $\varsigma'=a\varsigma$ on $F$ for a constant $a\ne0$.
Multiplication by a twelfth root of $a$ maps the root cover for $\varsigma$ onto the root cover for $\varsigma'$ over $F$.
It maps components to components, and $\mu_{12}$ permutes the components of each root cover transitively.
In particular, the degree $m$ depends only on $F$.
It is constant over each disk $\Delta$, hence constant on the connected set $B$.

\emph{The fiber period is constant.}
For $c\in B$, let $\tau(c)$ be the class modulo $\Z$ of the period ratio of $P_c$.
By the preceding paragraph and \cref{lem:kodaira-structure}\ref{it:kodaira-iso}, it depends only on $c$.
By \cref{lem:kodaira-family}\ref{it:family-ratio}, applied to $f\circ\rho\colon\mathcal P\to\Delta$, it has local holomorphic lifts to the upper half plane.
Thus $\exp(2\pi i\tau)$ is a holomorphic function on $B$ with absolute value less than one.
It extends holomorphically over the finite set $\PP^1\setminus B$ by Riemann's theorem on removable singularities, and it is constant on $\PP^1$.
We fix a number $\tau$ in the upper half plane in this constant class.
On every cover $P_c$, we choose $h$ such that the period ratio is $\tau$.
This determines $h$.
By \cref{lem:kodaira-family}\ref{it:family-classes} and \ref{it:family-ratio}, the classes $e$ and $h$ are locally constant in the families $\mathcal P$, because a continuous function with integral values is locally constant.

\subsection{Restricting a global class}\label{subsec:restrict-kodaira}

We show that no class in $H^1(X,\cO_X)$ restricts to $\iota(h^*)$ on the elliptic fibers of all the covers $P_c$.
Let $c\in B$, let $\rho\colon P\to F$ be a cover of $F=X_c$ as in \cref{subsec:kodaira-covers}, and let $p\colon P\to E$ and $T$ be as in \cref{subsec:kodaira-structure}.
For $w\in H^1(P,\cO_P)$ and a fiber $T_1$ of $p$, define $\lambda(w)\in\C$ by
\begin{equation}\label{eq:kodaira-coefficient}
w|_{T_1}=\lambda(w)\,\iota(h^*) .
\end{equation}
This number does not depend on $T_1$.
Indeed, $h^1(\cO)=1$ on every fiber of $p$, so $R^1p_*\cO_P$ is a line bundle on $E$ that commutes with restriction to points, by \cref{subsec:tools}.
The local system $R^1p_*\Z$ is constant because the transition maps of a principal bundle are translations, and $h^*$ is a section of it.
Hence $\iota(h^*)$ is a holomorphic section of $R^1p_*\cO_P$ without zeros.
The class $w$ defines a holomorphic section as well, and the quotient of the two sections is a holomorphic function on $E$, hence constant.

For $v\in H^1(X,\cO_X)$, put $\lambda_c(v)=\lambda(\rho^*v|_P)$.
It depends only on $c$ and $v$.
Indeed, an isomorphism $\varphi\colon P\to P'$ over $F$ between two covers satisfies $\varphi^*(\rho')^*v=\rho^*v$, and $\varphi^*(h')^*=h^*$ by \cref{lem:kodaira-structure}\ref{it:kodaira-iso}.

\begin{lemma}\label{lem:kodaira-no-class}
Let $X$ and $f$ be as in \cref{prop:kodaira}, and suppose that the smooth fibers of $f$ are Kodaira surfaces.
Let $\lambda_c$ be the coefficients defined in \cref{subsec:restrict-kodaira}.
Then no class $v\in H^1(X,\cO_X)$ satisfies $\lambda_c(v)=1$ for all regular values $c$.
\end{lemma}

\begin{proof}
Suppose that $v$ is such a class, and let $N_0$ be the line bundle $\exp(2\pi i\tau v)$ on $X$.
The idea is that $\rho^*N_0$ comes from a line bundle of nonzero degree on $E$, which gives too many sections on the fibers.

Fix $c\in B$ and $\rho\colon P\to F$.
On a fiber $T_1$ of $p$, \eqref{eq:kodaira-coefficient} and \eqref{eq:kodaira-relation} give $\tau\rho^*v|_{T_1}=\tau\,\iota(h^*)=\iota(-e^*)$.
By the exponential sequence, $\rho^*N_0$ is trivial on $T_1$.
Hence $h^0(T_1,\rho^*N_0)=1$ for every fiber, and by \cref{subsec:tools} the sheaf $L=p_*\rho^*N_0$ is a line bundle on $E$ that commutes with restriction to points.
The evaluation map $p^*L\to\rho^*N_0$ is surjective on every fiber, since a nonzero section of a trivial line bundle has no zeros.
So $\rho^*N_0\cong p^*L$.

The degree of $L$ is not zero.
Otherwise, $L=\exp(2\pi iu)$ for some $u\in H^1(E,\cO_E)$.
Then $\exp\bigl(2\pi i(\tau\rho^*v-p^*u)\bigr)$ is trivial, and $\tau\rho^*v-p^*u=\iota(y)$ for some $y\in H^1(P,\Z)$ by the exponential sequence.
The class $p^*u$ vanishes on $T_1$, and $y|_{T_1}=nh^*$ for an integer $n$ by \cref{lem:kodaira-structure}\ref{it:kodaira-dual}.
Restricting to $T_1$ gives $\tau\,\iota(h^*)=n\,\iota(h^*)$, so $\tau=n$ is real, a contradiction.

Since $B$ is uncountable, there is a sign $\epsilon\in\{1,-1\}$ such that $\epsilon\deg L>0$ for uncountably many $c$.
Put $N=N_0^{2m\epsilon}$.
For these $c$, the bundle $L^{2m\epsilon}$ has degree at least $2m$, so it has at least $2m$ independent sections by Riemann--Roch on $E$.
Their pullbacks are independent sections of $\rho^*N\cong p^*L^{2m\epsilon}$.
By \eqref{eq:kodaira-direct-image},
\[
H^0(P,\rho^*N)=\bigoplus_{i=0}^{m-1}H^0\bigl(F,(N\otimes K_X^{-i})|_F\bigr).
\]
Hence some $i$ gives a summand of dimension at least two.
One index $i$ occurs for uncountably many $c$.
For this $i$, the line bundle $N\otimes K_X^{-i}$ on $X$ contradicts \cref{lem:linear-systems}.
\end{proof}

Take the section $\gamma$ of $R^1f_*\Z$ without zeros and its image $\beta\in H^1(X,\cO_X)$ from \cref{lem:sections}.
For $c\in B$, we have $\beta|_{X_c}=\iota(\gamma_c)$, so $\rho^*\beta|_{T_1}=\iota(\rho^*\gamma_c|_{T_1})$.
By \cref{lem:kodaira-structure}\ref{it:kodaira-dual}, $\rho^*\gamma_c|_{T_1}=n(c)\,h^*$ with $n(c)\in\Z$, and so $\lambda_c(\beta)=n(c)$.
The integer $n(c)$ is the value of $\rho^*\gamma$ on $h$.
In a family $\mathcal P$ over a disk, $\gamma$ is a class on $X_\Delta$ and $h$ is one element of $\pi_1(\mathcal P)$, so $n$ is locally constant.
Since $B$ is connected, $n$ is constant.
If $n\ne0$, the class $v=\beta/n$ would satisfy $\lambda_c(v)=1$ for all $c$, contrary to \cref{lem:kodaira-no-class}.
Hence $n=0$.

So $\rho^*\gamma_c$, as a homomorphism $\pi_1(P)\to\Z$, vanishes on $\pi_1(T)$.
By \cref{lem:kodaira-structure}\ref{it:kodaira-center}, it factors through $\pi_1(E)$, that is,
\begin{equation}\label{eq:kodaira-eta}
\rho^*\gamma_c=p^*\eta_c\qquad\text{for some }\eta_c\in H^1(E,\Z).
\end{equation}
The class $\eta_c$ is not zero, because $\gamma_c\ne0$ in the torsion-free group $H^1(F,\Z)$ and $\rho^*$ is injective on rational cohomology by transfer.

\emph{The secondary case.}
Suppose that the fibers $F$ are secondary Kodaira surfaces.
Let $\zeta\in\mu_m$ act on $P$.
By \cref{lem:kodaira-structure}\ref{it:kodaira-iso}, it induces an automorphism $\zeta_E$ of $E$ with $p\circ\zeta=\zeta_E\circ p$.
Since $\rho\circ\zeta=\rho$, \eqref{eq:kodaira-eta} gives $p^*\zeta_E^*\eta_c=p^*\eta_c$.
The map $p^*$ is injective on $H^1(E,\Z)$, because $\pi_1(P)\to\pi_1(E)$ is surjective.
So $\zeta_E^*$ fixes the nonzero class $\eta_c$.
An automorphism of $E$ acts on $H^1(E,\C)$ with eigenvalues $\epsilon$ and $\bar\epsilon$, where $\epsilon$ is the root of unity by which it multiplies the holomorphic one-forms.
A fixed nonzero class forces $\epsilon=1$, so $\zeta_E^*$ is the identity on $H^1(E,\Q)$.
Thus the two-dimensional space $p^*H^1(E,\Q)$ consists of invariants of $\mu_m$ in $H^1(P,\Q)$.
By transfer, these invariants are $\rho^*H^1(F,\Q)$, of dimension $b_1(F)=1$.
This contradiction excludes secondary Kodaira surfaces.

\subsection{A second class in the primary case}\label{subsec:kodaira-primary}

Suppose now that the smooth fibers are primary Kodaira surfaces.
Then we take $P_c=X_c$ and $\rho$ the identity, and \cref{lem:kodaira-family} applies to $f$ over every disk in $B$.
We construct a second class in $H^1(X,\cO_X)$ and compute its coefficient $\lambda_c$ with a volume form.

\emph{Normalization of the base curves.}
Fix $c\in B$ and write $P=X_c$.
By \eqref{eq:kodaira-eta}, $\gamma_c=p^*\eta_c$.
Write $\eta_c=k\eta^0$ with an integer $k>0$ and a primitive class $\eta^0$.
There is a positively oriented basis $(e_E,h_E)$ of $H_1(E,\Z)$ with $\eta^0(e_E)=0$ and $\eta^0(h_E)=1$.
The class $e_E$ is unique, and $h_E$ is unique up to adding multiples of $e_E$.
Let $\theta$ be the holomorphic one-form on $E$ with $\int_{e_E}\theta=1$, and put $\tau_E=\int_{h_E}\theta$.
Its class modulo $\Z$ depends only on $c$.
Indeed, by \cref{lem:kodaira-structure}\ref{it:kodaira-iso} for the identity of $P$, two bundle structures on $P$ have the same fibers and isomorphic base curves, and the isomorphism respects $\eta_c$.
Over a disk $\Delta\subset B$, the section $\gamma$ is a class on $X_\Delta$.
So $k$ is constant, and there are classes $a_1,a_2\in H_1(X_\Delta,\Z)$ that map to $e_E,h_E$ for every $c\in\Delta$.
By \cref{lem:kodaira-family}\ref{it:family-base}, $\tau_E$ is holomorphic on $\Delta$.
As for $\tau$ in \cref{subsec:kodaira-covers}, the function $\exp(2\pi i\tau_E)$ on $B$ is constant.
We choose $h_E$ such that $\tau_E$ is one fixed number in the upper half plane.
By \eqref{eq:bilinear},
\begin{equation}\label{eq:kodaira-base-pairing}
\int_E\theta\wedge\eta_R=\int_{e_E}\theta\cdot\eta_c(h_E)-\int_{h_E}\theta\cdot\eta_c(e_E)=k
\end{equation}
for every closed real one-form $\eta_R$ on $E$ in the class $\eta_c$.

\emph{The volume form.}
Let $\sigma_c$ be the holomorphic two-form on $P$ for which the one-form $\alpha=\sigma_c/p^*\theta$ on the fibers of $p$ has integral one over $e$.
Then $\int_h\alpha=\tau$.
By \cref{lem:kodaira-family}\ref{it:family-form}, with $a_1$ as above, the forms $\sigma_c$ are the restrictions of a holomorphic section of $K_{X/\PP^1}=K_X\otimes f^*K_{\PP^1}^{-1}$ over $X_\Delta$.
The form $\sigma_c$ is determined by $e$, $e_E$ and the bundle structure, so it depends only on $c$.
Hence these forms define a section $\sigma$ of $f_*K_{X/\PP^1}$ over $B$.

We use integration along the fibers of $p$.
For a two-form $\phi$ on $E$ and a two-form $\chi$ on $P$,
\begin{equation}\label{eq:kodaira-fubini}
\int_Pp^*\phi\wedge\chi=\int_E\Bigl(\int_{p^{-1}(y)}\chi\Bigr)\phi(y),
\end{equation}
by Fubini's theorem in bundle charts.
Only the restriction of $\chi$ to the fibers enters.
By \eqref{eq:kodaira-quotient}, $\sigma_c=p^*\theta\wedge\tilde\alpha$ locally, where $\tilde\alpha$ restricts to $\alpha$ on the fibers.
Since one-forms anticommute, $\sigma_c\wedge\bar\sigma_c=-p^*(\theta\wedge\bar\theta)\wedge\tilde\alpha\wedge\bar{\tilde\alpha}$.
By \eqref{eq:bilinear}, $\int_{T_1}\alpha\wedge\bar\alpha=\bar\tau-\tau=-2i\operatorname{Im}\tau$ on every fiber $T_1$ of $p$, and $\int_E\theta\wedge\bar\theta=-2i\operatorname{Im}\tau_E$.
Hence \eqref{eq:kodaira-fubini} gives
\begin{equation}\label{eq:kodaira-mass}
\int_{X_c}\sigma_c\wedge\bar\sigma_c=4\operatorname{Im}\tau\operatorname{Im}\tau_E\qquad\text{for all }c\in B .
\end{equation}

\emph{Extension over the critical values.}
Let $\Delta$ be a disk about a critical value $c_1$, with coordinate $t$ and with $\Delta^*\subset B$.
On $X_\Delta^*$, the product $\Upsilon=dt\wedge\sigma$ is a holomorphic three-form.
The form $i\,\Upsilon\wedge\bar\Upsilon=(i\,dt\wedge d\bar t)\wedge\sigma\wedge\bar\sigma$ is a positive multiple of the Lebesgue measure in local coordinates, with factor the squared absolute value of the coefficient of $\Upsilon$.
By Fubini's theorem for the submersion $f$ and \eqref{eq:kodaira-mass},
\[
\int_{X_\Delta^*}i\,\Upsilon\wedge\bar\Upsilon=4\operatorname{Im}\tau\operatorname{Im}\tau_E\int_{\Delta^*}i\,dt\wedge d\bar t<\infty .
\]
So the coefficient of $\Upsilon$ in a coordinate chart of $X_\Delta$ is locally in $L^2$ and holomorphic outside the analytic set $X_{c_1}$.
By \cite[Chapter~VIII, Lemma~7.3]{De12}, it satisfies the Cauchy--Riemann equations as a distribution on the chart, so it is holomorphic.
Thus $\Upsilon$ extends to a holomorphic section of $K_X$ over $X_\Delta$.

The sheaf $f_*K_X$ is coherent and torsion-free of rank $h^0(K_F)=1$, hence free on $\Delta$ with a generator $\psi$.
Write $\Upsilon=u(t)\psi$ with $u$ holomorphic on $\Delta$.
If $u(c_1)=0$, then $\Upsilon/t$ would be holomorphic on $X_\Delta$ and in $L^2$ over the tube of a smaller closed disk.
But the same computation gives the integral of $\lvert t\rvert^{-2}$ over a punctured disk, which is infinite.
Hence $u(c_1)\ne0$, and $\Upsilon$ generates $f_*K_X$ near $c_1$.
So $\sigma=\Upsilon\otimes(dt)^{-1}$ extends to a generator of $f_*K_{X/\PP^1}$ near $c_1$.
At $c\in B$, the section $\sigma$ generates this sheaf as well, since $\sigma_c\ne0$ in $H^0(X_c,K_{X_c})$.
Therefore $f_*K_{X/\PP^1}\cong\cO_{\PP^1}$ and $f_*K_X\cong K_{\PP^1}=\cO(-2)$.

\emph{A second class.}
By Serre duality, $h^3(\cO_X)=h^0(K_X)=h^0(\PP^1,\cO(-2))=0$.
In the Leray spectral sequence of $f$ and $K_X$, the group $H^1(\PP^1,f_*K_X)$ injects into $H^1(X,K_X)$.
Hence $h^2(\cO_X)=h^1(K_X)\ge h^1(\PP^1,\cO(-2))=1$.
Riemann--Roch gives $\chi(\cO_X)=\tfrac1{24}\int_Xc_1c_2=0$, since $H^2(X,\Q)=0$.
Therefore $h^1(\cO_X)=1+h^2(\cO_X)-h^3(\cO_X)\ge2$.
Choose $v\in H^1(X,\cO_X)$ linearly independent of $\beta$.

There is a point $c_0\in B$ such that $\beta$ and $v$ restrict to linearly independent classes on $X_{c_0}$.
Indeed, $\mathcal R=R^1f_*\cO_X$ is locally free by \cref{lem:direct-image}, and $H^1(X,\cO_X)=H^0(\PP^1,\mathcal R)$ by \cref{lem:sections}.
By \cref{subsec:tools}, the fiber of $\mathcal R$ at $c$ injects into $H^1(X_c,\cO_{X_c})$.
Since $\beta|_{X_c}\ne0$ for every $c\in\PP^1$ by \cref{lem:sections}, the section $\beta$ of $\mathcal R$ has no zeros.
If the values of $v$ and $\beta$ were dependent at every point of $B$, then $v=u\beta$ with a holomorphic function $u$ on $\PP^1$.
A holomorphic function on $\PP^1$ is constant, contrary to the choice of $v$.

\emph{The pairing.}
Represent $\beta$ and $v$ by $\bar\partial$-closed forms $\beta',v'$ of type $(0,1)$ on $X$.
For $c\in B$, put
\[
J(c)=\int_{X_c}\sigma_c\wedge\beta'\wedge v' .
\]
The integral depends only on the classes of $\beta'$ and $v'$ in $H^1(X_c,\cO_{X_c})$.
Indeed, for a function $u$, the form $\sigma_c\wedge\beta'\wedge\bar\partial u$ equals $-d(u\,\sigma_c\wedge\beta')$ on $X_c$, because $\sigma_c\wedge\beta'$ is $\bar\partial$-closed of type $(2,1)$.
The same holds with the roles of $\beta'$ and $v'$ exchanged.

The function $J$ is constant.
To see this, let $\Delta$ be a disk in $\PP^1$ with coordinate $t$ that contains at most one critical value, and let $\Upsilon$ be the holomorphic three-form on $X_\Delta$ equal to $dt\wedge\sigma$ over $\Delta\cap B$.
The form $\Upsilon\wedge\beta'\wedge v'$ is $\bar\partial$-closed of type $(3,2)$, hence closed.
Its direct image under the proper map $f$ is a closed current of type $(1,0)$ on $\Delta$, since the direct image commutes with $d$.
A closed current of type $(1,0)$ on a disk is $J_\Delta(t)\,dt$ with $J_\Delta$ holomorphic.
Over $\Delta\cap B$, the direct image is integration along the fibers, so $J_\Delta=J$ there.
Under a change of the coordinate $t$, both $\Upsilon$ and $dt$ are multiplied by the same factor.
So $J$ extends to a holomorphic function on $\PP^1$, which is constant.

The constant $J$ is not zero.
Indeed, on $P=X_{c_0}$ the pairing $(w_1,w_2)\mapsto\int_P\sigma_{c_0}\wedge w_1'\wedge w_2'$ on $H^1(P,\cO_P)$ is alternating, because forms of type $(0,1)$ anticommute.
It is nondegenerate, because multiplication by the form $\sigma_{c_0}$ without zeros identifies $H^1(P,\cO_P)$ with $H^1(P,K_P)$ and Serre duality pairs these two spaces perfectly.
Since $h^1(\cO_P)=2$ by \cref{subsec:surfaces}, the pairing is nonzero on every pair of independent classes, in particular on $\beta|_P$ and $v|_P$.

Finally, we evaluate $J(c)$ for $c\in B$, with $P=X_c$.
By \eqref{eq:kodaira-eta} and \cref{subsec:tools}, the class $\beta|_P=\iota(p^*\eta_c)$ is represented by $p^*\eta_R^{0,1}$, where $\eta_R$ is a closed real one-form on $E$ in the class $\eta_c$.
With $\sigma_c=p^*\theta\wedge\tilde\alpha$ as above,
\[
\sigma_c\wedge p^*\eta_R^{0,1}\wedge v'=-p^*\bigl(\theta\wedge\eta_R^{0,1}\bigr)\wedge\tilde\alpha\wedge v' .
\]
On a fiber $T_1$ of $p$, the form $v'$ represents $\lambda_c(v)\,\iota(h^*)$, so it equals $\lambda_c(v)\,h_R^{0,1}+\bar\partial u$ for a closed real one-form $h_R$ in the class $h^*$ and a function $u$.
The products of $\alpha$ with $\bar\partial u$ and with the part of $h_R$ of type $(1,0)$ integrate to zero and vanish, respectively.
By \eqref{eq:bilinear},
\[
\int_{T_1}\alpha\wedge v'=\lambda_c(v)\int_{T_1}\alpha\wedge h_R=\lambda_c(v)\Bigl(\int_e\alpha\cdot h^*(h)-\int_h\alpha\cdot h^*(e)\Bigr)=\lambda_c(v).
\]
In the same way, $\int_E\theta\wedge\eta_R^{0,1}=\int_E\theta\wedge\eta_R=k$ by \eqref{eq:kodaira-base-pairing}.
So \eqref{eq:kodaira-fubini} gives
\begin{equation}\label{eq:kodaira-value}
J(c)=-k\,\lambda_c(v)\qquad\text{for all }c\in B .
\end{equation}
Since $J$ is a nonzero constant and $k$ is constant, $\lambda_c(v)$ is a nonzero constant $\lambda_0$.
The class $v/\lambda_0$ then contradicts \cref{lem:kodaira-no-class}.
This excludes primary Kodaira surfaces and completes the proof of \cref{prop:kodaira}. \qed
\section{Hopf surfaces}\label{sec:hopf}

Suppose $b_1(X)=b_2(X)=0$ and every smooth fiber of the fibration $f\colon X\to\PP^1$ is a Hopf surface.
A twisted anticanonical power provides a hypersurface meeting every fiber.
Its multiples give the twists in \cref{lem:euler}.

\begin{lemma}\label{lem:anticanonical}
Let $F$ be a Hopf surface.
Then $H^0(F,K_F^{-k})\ne0$ for some $k\ge1$.
\end{lemma}

\begin{proof}
Suppose first that $F=(\C^2\setminus\{0\})/\langle\psi\rangle$ with a contraction $\psi$ as in \eqref{eq:contraction}.
A bivector field $g\,\partial_x\wedge\partial_y$ is invariant under $\psi$ if and only if $g\circ\psi=a_1a_2g$.
If $b=0$, the function $g=xy$ satisfies this condition.
If $b\ne0$, then $a_1=a_2^m$, and $g=y^{m+1}$ satisfies it.
So $K_F^{-1}$ has a nonzero section.

In general, take a finite-index subgroup of $\pi_1(F)$ generated by a contraction \cite[p.~222]{Kt75}.
The intersection of its conjugates is normal of finite index and generated by a positive power of that contraction.
This gives an unramified Galois cover $\widehat F\to F$ of degree $k$ by a primary Hopf surface.
The product of the $k$ deck translates of a nonzero anticanonical section on $\widehat F$ descends to a nonzero section of $K_F^{-k}$.
\end{proof}

\begin{proposition}\label{prop:hopf}
Let $f\colon X\to\PP^1$ be a fibration of a threefold $X$ with $b_1(X)=b_2(X)=0$.
If every smooth fiber is a Hopf surface, the conclusion of \cref{lem:euler} holds for each vector bundle $V$ on $X$.
In particular, $e(X)=0$ and $b_3(X)=2$.
\end{proposition}

\begin{proof}
Let $B$ be the set of regular values.

\emph{The support of every fiber is irreducible.}
Let $\Sigma$ be a finite nonempty set that contains the critical values.
Since $b_1=1$ for the smooth fibers, \cref{lem:components} gives $k_\Sigma\le|\Sigma|$.
Each of the $|\Sigma|$ fibers over $\Sigma$ has at least one component, so each has exactly one.

\emph{A hypersurface that meets every fiber.}
By \cref{lem:anticanonical}, some fixed $k\ge1$ gives $h^0(X_c,K_{X_c}^{-k})>0$ for uncountably many $c\in B$.
This locus is closed analytic in $B$ by adjunction and \cref{subsec:tools}, so it equals $B$.
Thus $f_*K_X^{-k}$ has positive rank.
For large $j$, take a nonzero section $\sigma$ of $K_X^{-k}\otimes f^*\cO(j)$.
Its divisor contains only finitely many fibers, so $\sigma$ restricts nontrivially to a general smooth fiber $F$.
A zero-free restriction would trivialize $K_F^k$, contradicting $\kappa(F)=-\infty$.
Hence some irreducible component $H$ of the divisor of $\sigma$ dominates $\PP^1$.

\emph{Vanishing on the fibers.}
Let $W$ be any vector bundle on $X$.
Let $c\in\PP^1$, and write $X_c=m_cS_c$ with $S_c$ reduced and irreducible.
Since $H$ meets $S_c$ and does not contain it, $H|_{S_c}$ is a nonzero effective Cartier divisor.
The sheaf $\cO_{X_c}$ has a filtration with quotients $\cO_X(-iS_c)|_{S_c}$ for $0\le i<m_c$.
\Cref{lem:vanishing-twist}, applied to $S_c$ and the bundles $W(-iS_c)|_{S_c}$, gives
\[
H^0\bigl(X_c,W(-nH)|_{X_c}\bigr)=0\qquad\text{for all sufficiently large }n,
\]
where the bound on $n$ may depend on $c$.
To remove this dependence, let $Z_n$ be the set of $c\in\PP^1$ for which this space is not zero.
It is a closed analytic subset of $\PP^1$.
Multiplication by the section of $\cO_X(H)$ defining $H$ injects $W(-(n+1)H)|_{X_c}$ into $W(-nH)|_{X_c}$ because $X_c$ is Cohen--Macaulay and $H$ contains none of its components.
So $Z_{n+1}\subset Z_n$, and the intersection of all $Z_n$ is empty.
Since $\PP^1$ is compact, $Z_n$ is empty for large $n$.

Choose such an $n$ that is also divisible by $|H^2(X,\Z)|$.
Then $L_W=\cO_X(-nH)$ lies in $\Pic^0(X)$ by \eqref{eq:torsion-chern} and satisfies \eqref{eq:fibre-vanishing}.
Taking $W=V$ and $W=V^\vee\otimes K_X$ gives both twists required by \cref{lem:euler}.
Hence the lemma gives the vanishing for a general twist of $V$.
Taking $V=T_X$ gives $e(X)=0$, hence $b_3(X)=2$ by Poincar\'e duality.
\end{proof}
\section{Translations near an irreducible support}\label{sec:bielliptic}

We extend translations of bielliptic fibers to an unramified cover of a neighborhood of a fiber with irreducible support.

\begin{lemma}\label{lem:bielliptic-monodromy}
Let $X$ be a threefold with $b_1(X)=b_2(X)=0$, and let $f\colon X\to\PP^1$ be a fibration whose smooth fibers are bielliptic surfaces.
Let $B$ be the set of regular values, and let $\gamma$ and $\beta$ be the sections of \cref{lem:sections}.
Then $R^1f_*\cO_X$ has frame $\beta$, and
\[
\Pic^0(X)=\{\exp(2\pi iz\beta):z\in\C\}.
\]
The local system $R^1f_*\Z|_B$ is trivial of rank two.
It has a frame $(\gamma',\delta)$ such that $\gamma|_B$ is a positive integral multiple of $\gamma'$ and $\iota(\delta)=\tau\iota(\gamma')$ for a constant $\tau\in\mathbb H$.
\end{lemma}

\begin{proof}
By \cref{lem:direct-image}, $R^1f_*\cO_X$ is a line bundle.
The section $\beta$ does not vanish at any point by \cref{lem:sections}\ref{it:nowhere-zero}, so it is a frame.
Leray gives $H^1(X,\cO_X)=\C\beta$, which proves the assertion on $\Pic^0(X)$.

On a smooth fiber, $H^1(F,\Z)$ is free of rank two and $\iota\colon H^1(F,\R)\to H^1(F,\cO_F)$ is an isomorphism by \cref{lem:real-classes}\ref{it:real-injective}.
The complex orientation of the target orients the integral local system.
Since $\gamma$ never vanishes, it is a positive integral multiple of a primitive section $\gamma'$.
Complete $\gamma'$ locally to an oriented basis $(\gamma',\delta)$.
The period ratio $\tau$ defined by $\iota(\delta)=\tau\iota(\gamma')$ is holomorphic with positive imaginary part.
Monodromy fixes $\gamma'$ and preserves orientation, so it takes $\delta$ to $\delta+n\gamma'$ and $\tau$ to $\tau+n$ for an integer $n$.
Hence $e^{2\pi i\tau}$ is a bounded holomorphic function on $B$.
It extends to $\PP^1$ and is constant, so $\tau$ is constant and $n=0$ for every loop.
\end{proof}

\begin{proposition}\label{prop:translations}
Let $X$ be a threefold with $b_1(X)=b_2(X)=0$, and let $f\colon X\to\PP^1$ be a fibration whose smooth fibers are bielliptic surfaces.
Let $mS$ be a fiber with $S$ reduced and irreducible, and let $\Delta$ be a sufficiently small disk about its image, with coordinate $t$ vanishing there.
The kernel of $H_1(X_\Delta^*,\Q)\to H_1(X_\Delta,\Q)$ is generated by one meridian, whose image in $H_1(\Delta^*,\Q)$ is nonzero.
Restriction induces an isomorphism $H^1(X_\Delta,\Q)\to H^1(F,\Q)$ for every smooth fiber $F$ in the tube.

The normalization $\widehat X$ of the base change by $t=s^m$ is a connected unramified cover $p\colon\widehat X\to X_\Delta$ of degree $m$.
Its central fiber $\widehat S$ is reduced and connected.
There are an elliptic curve $E_0$ and a holomorphic map $\varpi\colon X_\Delta\to E_0$ inducing an isomorphism on rational first cohomology.
Put $x=\varpi\circ p$.
The restriction of $x$ to each smooth fiber is its Albanese map followed by an isogeny and a translation, and $x$ is nonconstant on each component of $\widehat S$.
After shrinking the disk, an elliptic curve $E$ acts holomorphically on $\widehat X$ over the $s$-disk.
The composition of every orbit map with $x$ is an isogeny followed by a translation.
\end{proposition}

\begin{proof}
We first construct the map to $E_0$ and the cover.
On the cover, we lift an invariant vector field on $E_0$ to a holomorphic vector field tangent to the fibers.

By \cref{lem:bielliptic-monodromy}, $R^1f_*\Q$ is constant of rank two over $\Delta^*$.
Since $H^2(\Delta^*,\Q)=0$, Leray gives $b_1(X_\Delta^*)=b_1(\Delta^*)+2=3$.
By transversality as in \cref{subsec:meridians}, $H_1(X_\Delta^*,\Q)\to H_1(X_\Delta,\Q)$ is surjective with kernel spanned by the meridians of $S$.
They are homologous up to sign, because $S$ is irreducible and its regular locus is connected.
The meridian winds $m$ times around the center, so $b_1(X_\Delta)=2$.
Thus the injection in \cref{lem:sections}\ref{it:fibre-restriction} is an isomorphism.

Lift the frame $(\gamma',\delta)$ of \cref{lem:bielliptic-monodromy} to rational cohomology classes on $X_\Delta$.
The image of $\delta-\tau\gamma'$ in $H^1(X_\Delta,\cO)$ vanishes over the punctured disk.
It vanishes on the disk because $R^1f_*\cO_X$ is locally free by \cref{lem:direct-image}.
The sequence $0\to\C\to\cO\to d\cO\to0$ gives a closed holomorphic one-form representing $\delta-\tau\gamma'$ in $H^1(X_\Delta,\C)$.
Its periods form a finitely generated rank-two subgroup of $\Q+\Q\tau$ and hence a lattice in $\C$.
Here, finite generation follows from a retraction of the tube onto $S$.
Integration modulo this lattice gives $\varpi\colon X_\Delta\to E_0$, and its pullback on rational first cohomology is an isomorphism.
Since $X_\Delta$ retracts onto $S$, the map is nonconstant on $S$.

Locally, $t$ is the $m$-th power of a defining equation of $S$.
The normalization of the root base change separates the $m$ local sheets, so $p$ is unramified of degree $m$ and $s$ defines the reduced divisor $\widehat S$.
The fibers over nonzero $s$ are connected smooth fibers of $f$.
Every component of $\widehat X$ meets the punctured tube, so $\widehat X$ is connected.
The central fiber is connected by the argument in \cref{lem:reduction-curve}.
Every component of $\widehat S$ maps onto $S$, so $x$ is nonconstant on each component.
On each smooth fiber, $x$ is nonconstant and hence factors through its Albanese map followed by an isogeny and a translation.
The Albanese map is the projection to the quotient of the first elliptic factor by \cref{subsec:surfaces}.
In particular, $(x,s)$ is a submersion away from $\widehat S$.

The twelfth power of the canonical bundle of every smooth fiber is trivial by \cref{subsec:surfaces}.
A generator of the rank-one sheaf $f_*K_X^{12}$ on the disk has divisor supported on $S$.
If the order along $S$ is $a$, the pullback has divisor $a\widehat S$ since $p$ is unramified.
Dividing by $s^a$ gives a nowhere-zero section $\sigma$ of $K_{\widehat X}^{12}$.
Let $dx$ be the pullback by $x$ of a nonzero invariant differential on $E_0$.
The locus $Z=\{ds\wedge dx=0\}$ is contained in $\widehat S$ and has dimension at most one, because $s$ vanishes simply and $x$ is nonconstant at a general point of each component of $\widehat S$.

We next show that, outside a finite subset of $\widehat S$, there are local holomorphic vector fields $\eta$ with $ds(\eta)=0$ and $dx(\eta)=1$.
The proof uses a volume density.
In local coordinates $(z_1,z_2,z_3)$ of $\widehat X$, write $\sigma=u\,(dz_1\wedge dz_2\wedge dz_3)^{12}$, and let $dV_\sigma$ be $\lvert u\rvert^{1/6}$ times the Lebesgue measure.
A change of coordinates with Jacobian determinant $J$ changes $u$ by the factor $J^{12}$ and the Lebesgue measure by the factor $\lvert J\rvert^{-2}$.
So $dV_\sigma$ is a smooth positive density on $\widehat X$ that does not depend on the coordinates.
Let $dy$ be the Haar probability measure on $E_0$ and $dA$ the Lebesgue measure on the $s$-disk.

For $s\ne0$, write $F_s$ for the fiber of $\widehat X$ over $s$.
In local coordinates $(s,z_1,z_2)$, write $\sigma=u\,(ds\wedge dz_1\wedge dz_2)^{12}$ and put $\sigma_s=u|_{F_s}(dz_1\wedge dz_2)^{12}$.
This is a section of $K_{F_s}^{12}$ without zeros that does not depend on the coordinates.
It defines a density $\lvert\sigma_s\rvert^{1/6}$ on $F_s$ in the same way, and $dV_\sigma=\lvert\sigma_s\rvert^{1/6}\,dA(s)$ off $\widehat S$ by Fubini's theorem.

Write $F_s=(E'\times E'')/G$ as in \cref{subsec:surfaces}.
The pullback of $\sigma_s$ to $E'\times E''$ is a constant multiple of the twelfth power of the invariant two-form, because a holomorphic function on a compact connected manifold is constant.
The translation of the factor $E'$ by a point $a$ commutes with $G$, which acts on $E'$ by translations.
So it descends to an automorphism $t_a$ of $F_s$ that preserves $\sigma_s$ and the density $\lvert\sigma_s\rvert^{1/6}$.
On $F_s$, the map $x$ is the projection to $E'/G$ followed by an isogeny and a translation.
Hence $x\circ t_a=x+\epsilon(a)$ for a surjective homomorphism $\epsilon\colon E'\to E_0$.

The restriction of $x$ to $F_s$ is a submersion, so $\lvert\sigma_s\rvert^{1/6}=dy\otimes\nu_{y,s}$ for smooth densities $\nu_{y,s}$ on the curves $x^{-1}(y)\cap F_s$.
The automorphism $t_a$ maps $\nu_{y,s}$ to $\nu_{y+\epsilon(a),s}$, because it preserves $\lvert\sigma_s\rvert^{1/6}$ and $dy$.
So the total mass of $\nu_{y,s}$ does not depend on $y$.
Since $dy$ has total mass one, this gives
\begin{equation}\label{eq:mass-on-levels}
\int_{x^{-1}(y)\cap F_s}\nu_{y,s}=I(s)\qquad\text{for all }y\in E_0,\quad\text{where }I(s)=\int_{F_s}\lvert\sigma_s\rvert^{1/6}>0 .
\end{equation}
In particular, the direct image of $dV_\sigma$ under $(x,s)$ is $I(s)\,dy\,dA(s)$ off $\widehat S$.
The curves $x^{-1}(y)\cap F_s$ need not be connected.

The inverse image $Y=x^{-1}(y)$ of a general point $y$ of $E_0$ is a smooth complex manifold of dimension two.
Indeed, $\{dx=0\}\subset Z$ has finite image since $x$ is constant on each of its curve components.
Adjunction trivializes the twelfth power of the canonical bundle of the inverse image.
Since the inverse image is closed, the restriction of $s$ to it is proper over a small disk.
For $y$ outside the finitely many values that $x$ takes on curves of $Z$ on which it is constant, the inverse image meets $Z$ in finitely many points.
Hence the compact central divisor $Q$ is reduced.
For each component $R$ of $Q$, adjunction and the fact that $Q$ is principal give
\[
2p_a(R)-2=R^2=-R\cdot(Q-R).
\]
Every component meeting another is smooth and rational with total intersection two.
Thus at most three components meet at a point, and three meet only in an ordinary triple point.
A component disjoint from the others has arithmetic genus one, so the genus drop under blowup bounds its multiplicities by two.
Hence every singularity of $Q$ has multiplicity two or is an ordinary triple point.

At a multiplicity-two point, choose local coordinates $(u,v)$ with $u$ transverse and $\partial^2s/\partial u^2\ne0$ at the point.
Translate $u$ by the solution of $\partial s/\partial u=0$ and absorb a square root of a unit.
The result is $s=u^2+h(v)$.
Reducedness makes the order $k$ of $h$ finite, and extraction of a $k$-th root of a unit gives $s=u^2+v^k$ with $k\ge2$.
At an ordinary triple point, the three simple tangent directions give three smooth branches after one blowup.
Let $u,v$ be equations of two of them, and write $s=U_0uvw$ with a unit $U_0$ and an equation $w$ of the third.
Then $w=uA_1+vA_2$ with units $A_1,A_2$, because the tangent directions are distinct.
In the coordinates $uA_1$ and $vA_2$, again denoted by $u$ and $v$, the germ $s$ is a unit times $uv(u+v)$.
Multiplying both coordinates by a cube root of this unit gives $s=uv(u+v)$.
The same normal forms hold with $x$ as parameter near a general point of a curve $\Gamma$ in $Z$ that dominates $E_0$.
Indeed, the restriction of $s$ to a level of $x$ is critical exactly on $Z$, so the points of $\Gamma$ are the singular points of the divisors $Q$.
For multiplicity two, choose the parameter where $k$ is locally constant.
Then $h$ is the $k$-th power of a local equation of $\Gamma$ in the coordinates $(v,x)$, times a unit.
For the triple point, the three branches vary holomorphically by the implicit function theorem after blowing up.

For some $\beta_0>1/2$, the function $|s|^{-2\beta_0}$ is locally integrable on $Y$ with respect to the Lebesgue measure in local coordinates.
At a smooth point, one needs $\beta_0<1$.
For $s=u^2+v^k$, scale $u$ by a square root of $v^k$ for fixed nonzero $v$.
The integral of $|\zeta^2+1|^{-2\beta_0}$ over the $\zeta$-plane is finite for $1/2<\beta_0<1$, and the remaining integral is bounded by a constant times the integral of $|v|^{k(1-2\beta_0)}$.
This is finite when $\beta_0<1/2+1/k$.
For $uv(u+v)$, one blowup gives the conditions $\beta_0<2/3$ at the exceptional curve and $\beta_0<1$ at the strict transforms.
There are finitely many singular points on the compact central divisor $Q$, so the same exponent works near all of $Q$.
Since $s$ is proper on $Y$, this neighborhood of $Q$ contains the part of $Y$ with $|s|<\epsilon$ for some $\epsilon>0$.
Since $dx$ has no zeros on $Y$, we have $dV_\sigma=dy\otimes\nu_Y$ along $Y$ for a smooth positive density $\nu_Y$ on $Y$, and $\nu_Y=\nu_{y,s}\,dA(s)$ off $Q$.
The density $\nu_Y$ is bounded by a multiple of the Lebesgue measure in local coordinates.
By \eqref{eq:mass-on-levels} and Fubini's theorem,
\begin{equation}\label{eq:mass-integrable}
\int_{0<|s|<\epsilon}|s|^{-2\beta_0}I(s)\,dA(s)=\int_{Y\cap\{0<|s|<\epsilon\}}|s|^{-2\beta_0}\,\nu_Y<\infty .
\end{equation}

Fix any point of $E_0$ and choose a local coordinate $z$ centered there.
Choose $0<\alpha<1$ close enough to one that $2\alpha+\beta_0>2$ and $\alpha+\beta_0>3/2$.
Let $V\subset E_0$ be the domain of $z$.
Since the direct image of $dV_\sigma$ under $(x,s)$ is $I(s)\,dy\,dA(s)$ and $\widehat S$ has measure zero,
\[
\int_{x^{-1}(V)\cap\{|s|<\epsilon\}}|z\circ x|^{-2\alpha}|s|^{-2\beta_0}\,dV_\sigma
=\int_V|z|^{-2\alpha}\,dy\cdot\int_{0<|s|<\epsilon}|s|^{-2\beta_0}I(s)\,dA(s).
\]
Both factors are finite, by $\alpha<1$ and by \eqref{eq:mass-integrable}.
So the function $|z\circ x|^{-2\alpha}|s|^{-2\beta_0}$ is locally integrable on $\widehat X$ near the inverse image of the chosen point.
Suppose a curve of $Z$ maps to the chosen point.
At a general smooth point of the curve, take a fixed small disk along it and two normal coordinates.
If $dx$ vanishes along the curve, the pullback $z\circ x$ is $O(r^2)$ and $s=O(r)$ on a normal bidisk of radius $r$.
The integral there is bounded below by a positive constant times $r^{4-4\alpha-2\beta_0}$, contradicting integrability as $r\to0$.
Otherwise, use $z\circ x$ as the first normal coordinate and choose a second normal coordinate.
Since $ds$ is proportional to the differential of $z\circ x$ along the curve, $s$ belongs to the ideal generated by $z\circ x$ and the square of the second coordinate.
On the region where $|z\circ x|<r^2$ and the second coordinate has absolute value less than $r$, the integral is bounded below by a positive constant times $r^{6-4\alpha-4\beta_0}$, again a contradiction.
Thus every curve of $Z$ dominates $E_0$.
The parameter-independent normal forms yield local lifts by differentiation with respect to $x$ at a general point of each curve.
The locus where no local lift exists is the support of the cokernel of $dx\colon\ker(ds)\to\cO_{\widehat X}$.
It is analytic, lies in the compact set $Z$, and contains no curve, so it is finite.

Let $s\ne0$ and write $F_s=(E'\times E'')/G$ with flat coordinates $z',z''$ on the two factors.
A holomorphic vector field on $F_s$ lifts to a $G$-invariant holomorphic vector field on $E'\times E''$, which has constant coefficients in $\partial/\partial z'$ and $\partial/\partial z''$.
An element of $G$ multiplies $\partial/\partial z''$ by its linear part on $E''$, and some linear part is not one because $E''/G$ is rational.
So the space of holomorphic vector fields on $F_s$ is spanned by the image of $\partial/\partial z'$.
The function $dx(\partial/\partial z')$ is a nonzero constant, because $x$ is the projection to $E'/G$ followed by an isogeny and a translation.
Hence $F_s$ carries exactly one holomorphic vector field $w_s$ with $dx(w_s)=1$.

Off $\widehat S$, the sheaf $\ker(ds)$ is the bundle of vector fields tangent to the fibers of $s$.
Since $h^0(F_s,T_{F_s})=1$ for all $s\ne0$, its direct image under $s$ is locally free of rank one on the punctured disk and commutes with restriction to points, by \cref{subsec:tools}.
For a local generator $\xi$, the function $dx(\xi)$ is holomorphic, constant on the fibers and without zeros, and $\xi/dx(\xi)$ restricts to $w_s$.
So the fields $w_s$ form a holomorphic field $w$ off $\widehat S$ with $ds(w)=0$ and $dx(w)=1$, and $w$ is the only such field.
By coherence, the image of $s_*\ker(ds)$ under $dx$ is a nonzero ideal in $\cO$ on the disk.
After shrinking, it is generated by $s^j$ for some $j\ge0$.
Choose a holomorphic section $w_j$ of $\ker(ds)$ with $dx(w_j)=s^j$.
If $j>0$, its restriction to $\widehat S$ is nonzero, since otherwise $w_j/s$ would be a section of $\ker(ds)$ with $dx(w_j/s)=s^{j-1}$, contrary to the choice of $j$.

Assume $j>0$.
We derive a contradiction by showing that $K_{\widehat X}$ would be trivial.

A local section $\Theta$ of $K_{\widehat X}^{-1}=\bigwedge^3T_{\widehat X}$ gives the vector field $\iota_{ds\wedge dx}\Theta$, which lies in $\ker(ds)\cap\ker(dx)$.
Near a point outside $Z$, there are coordinates $(s,x_1,z_3)$ with $dx_1=dx$.
There, the contraction maps $u\,\partial_s\wedge\partial_{x_1}\wedge\partial_{z_3}$ to $u\,\partial_{z_3}$, and $\ker(ds)\cap\ker(dx)$ is spanned by $\partial_{z_3}$.
So the contraction is an isomorphism from $K_{\widehat X}^{-1}$ onto $\ker(ds)\cap\ker(dx)$ outside $Z$.

Let $Z_0\subset\widehat S$ be the finite set where no local lift exists.
Let $U\subset\widehat X\setminus Z_0$ be an open set with a holomorphic field $\eta_U$ such that $ds(\eta_U)=0$ and $dx(\eta_U)=1$.
The field $w_j-s^j\eta_U$ lies in $\ker(ds)\cap\ker(dx)$.
So it equals $\iota_{ds\wedge dx}\Theta_U$ for a holomorphic section $\Theta_U$ of $K_{\widehat X}^{-1}$ over $U\setminus Z$.
Since $Z$ has codimension at least two, $\Theta_U$ extends to $U$ by Hartogs' theorem.
For a second such pair $(U_1,\eta_{U_1})$, the field $\eta_{U_1}-\eta_U$ lies in $\ker(ds)\cap\ker(dx)$ and is, in the same way, the contraction of a holomorphic section $\Xi$ of $K_{\widehat X}^{-1}$ over $U\cap U_1$.
Then $\Theta_U-\Theta_{U_1}=s^j\Xi$, which vanishes on $\widehat S$ because $j>0$.
Hence the restrictions of the sections $\Theta_U$ to $\widehat S$ agree on overlaps.
They define a section $\Theta$ of $K_{\widehat X}^{-1}|_{\widehat S}$ over $\widehat S\setminus Z_0$, and $\Theta$ extends to $\widehat S$ by \cref{subsec:tools}.

The section $\Theta$ is not zero.
Indeed, $w_j$ is not zero on the reduced surface $\widehat S$, so $w_j\ne0$ at some point of the dense open subset $\widehat S\setminus(Z\cup Z_0)$.
At this point, $\iota_{ds\wedge dx}\Theta_U=w_j\ne0$.
The product $\Theta^{12}\sigma$ is a holomorphic function on the compact connected reduced space $\widehat S$, hence a constant, and the constant is not zero because $\sigma$ has no zeros.
So $\Theta$ has no zeros, and a constant multiple $\kappa_0$ of $\Theta^{-1}$ is a section of $K_{\widehat X}|_{\widehat S}$ with $\kappa_0^{12}=\sigma$.

Let $R$ be the set of points $\kappa$ of the total space of $K_{\widehat X}$ with $\kappa^{12}=\sigma$.
Its projection to $\widehat X$ is an unramified cover of degree twelve, and $\kappa_0$ is a section of it over $\widehat S$.
By \cref{subsec:tools}, there is a homotopy of $X_\Delta$ from the identity to a map into $S$.
By the covering homotopy property, its composition with $p$ lifts to a homotopy $\widehat h_\vartheta$ of $\widehat X$ with $0\le\vartheta\le1$ and $\widehat h_0$ the identity.
The map $\widehat h_1$ has values in $\widehat S=p^{-1}(S)$.
For a point $y'$ of $\widehat X$, lift the path $\vartheta\mapsto\widehat h_{1-\vartheta}(y')$ to $R$ with initial point $\kappa_0(\widehat h_1(y'))$, and let $\widehat\kappa(y')$ be its endpoint.
By unique path lifting, $\widehat\kappa$ is a continuous section of $R$ over $\widehat X$.
A continuous section of an unramified cover of complex manifolds is holomorphic.
So $\widehat\kappa$ is a holomorphic section of $K_{\widehat X}$ with $\widehat\kappa^{12}=\sigma$, and $K_{\widehat X}$ is trivial.
For $s\ne0$, adjunction gives $K_{F_s}=K_{\widehat X}|_{F_s}$, which would be trivial.
This contradicts \cref{tab:surfaces}, since $F_s$ is bielliptic.
Hence $j=0$, and $w_0$ is a holomorphic field on $\widehat X$ that equals $w$ off $\widehat S$.

We write $w$ for this field on $\widehat X$.
It is complete because it is tangent to the compact fibers of the proper map $s$.
Let $\Phi_\zeta$, $\zeta\in\C$, be its flow.
Write $E_0=\C/\Lambda_0$ such that $dx$ is the pullback of the differential of the coordinate of $\C$.
Since $ds(w)=0$ and $dx(w)=1$, the flow preserves $s$ and satisfies $x\circ\Phi_\zeta=x+\zeta$ modulo $\Lambda_0$.

Let $s\ne0$.
On $F_s$, the field $w$ is a constant multiple of the image of $\partial/\partial z'$, so $\Phi_\zeta$ is the automorphism $t_a$ for the image $a$ of a constant multiple of $\zeta$ in $E'$.
The points $a$ of $E'$ with $t_a$ the identity form a finite group, because such a translation coincides on $E'\times E''$ with an element of $G$.
So the group $\Lambda_s$ of all $\zeta$ for which $\Phi_\zeta$ is the identity on $F_s$ is a lattice in $\C$.
It is contained in $\Lambda_0$ because $x\circ\Phi_\zeta=x+\zeta$, and it has finite index there.
The lattice $\Lambda_0$ has countably many subgroups of finite index, so one subgroup $\Lambda$ equals $\Lambda_s$ for uncountably many $s$.

Let $\zeta\in\Lambda$.
The fixed point set of $\Phi_\zeta$ is an analytic subset of $\widehat X$ that contains uncountably many fibers $F_s$.
Uncountably many of them lie over one compact subdisk, and an analytic set has finitely many irreducible components that meet a given compact set.
So the fixed point set has dimension three, and it equals the connected manifold $\widehat X$.
Hence the flow factors through the elliptic curve $E=\C/\Lambda$, which acts holomorphically on $\widehat X$ and preserves $s$.
The composition of an orbit map with $x$ sends the class of $\zeta$ to $x+\zeta$ modulo $\Lambda_0$.
It is the isogeny $\C/\Lambda\to\C/\Lambda_0$ followed by a translation.
\end{proof}
\section{The lower bound for bielliptic fibers}\label{sec:bound}

We prove the inequality in \cref{thm:bound} by extending a square-zero class from the smooth fibers.
Cohomology in this section has rational coefficients unless otherwise stated.
Let $f\colon X\to C$ satisfy the hypotheses of the inequality in \cref{thm:bound}, and suppose for a contradiction that $b_2(X)=0$.
Connectedness of the fibers and Leray give $C=\PP^1$.
By \cref{lem:bielliptic-monodromy}, the first cohomology local system on $B$ is trivial.
Applying \cref{lem:components} to the critical values and one regular value shows that exactly one fiber support is reducible, with two components.

Write a smooth fiber $F$ as $(E'\times E'')/G$ as in \cref{sec:preliminaries}.
In the invariant cohomology of the product, the second factor contributes only degrees zero and two, as $E''/G\cong\PP^1$.
Transfer gives a degree-two class $\alpha_F$ from the Albanese curve and a complementary class $\beta_F$ satisfying
\[
 H^*(F)=\bigwedge\nolimits^*H^1(F)\otimes\mathbb Q[\beta_F]/(\beta_F^2),
 \quad \dim H^1(F)=2,\quad \int_F\alpha_F\beta_F=1.
\]
Choose $\alpha_F$ to be the pullback of the positive integral generator of the second cohomology of the Albanese curve.
For this choice of $\alpha_F$, $\beta_F$ is the unique square-zero class satisfying $\int_F\alpha_F\beta_F=1$.
The class $\alpha_F$ comes from the exterior square of $H^1(F,\Z)$, since the Albanese map identifies the first integral cohomology groups.
Both classes are therefore monodromy invariant.

\begin{lemma}\label{lem:lift}
Let $f\colon X\to\PP^1$ satisfy the hypotheses of \cref{lem:bielliptic-monodromy}.
For a smooth fiber $F$, let $\beta_F$ be the rational square-zero class defined in \cref{sec:bound}.
The class $\beta_F$ has a unique square-zero lift $\beta_U$ for $U=X_B$ and for each $U=X_\Delta^*$.
For $V=H^1(X_\Delta^*)$, the lift $\beta_{X_\Delta^*}$ satisfies
\[
 \dim V=3,\qquad H^2(X_\Delta^*)=\bigwedge\nolimits^2V\oplus\mathbb Q\beta_{X_\Delta^*},
 \qquad \beta_{X_\Delta^*}\smile -\colon\bigwedge\nolimits^2V\xrightarrow{\sim}H^4(X_\Delta^*).
\]
\end{lemma}
\begin{proof}
The base of either space is homotopy equivalent to a graph.
The entire cohomology local system is trivial by the ring of $F$ and the invariance of $\alpha_F$ and $\beta_F$.
Leray therefore gives a surjection onto $H^j(F)$ with kernel the first cohomology of the base with coefficients in $H^{j-1}(F)$.
Products of two kernel classes vanish by the Leray filtration.
Multiplication by a lift of $\beta_F$ maps the degree-two kernel isomorphically to the degree-four kernel.
Thus there is a unique class in the degree-two kernel whose sum with the lift has square zero.
On $X_\Delta^*$, the base generator and two lifts of a basis of $H^1(F)$ have nonzero triple product.
Restriction to $F$ and the kernel description give the decomposition of $H^2(X_\Delta^*)$ and the isomorphism induced by cup product with $\beta_{X_\Delta^*}$.
\end{proof}

Uniqueness makes $\beta_{X_B}$ restrict to $\beta_{X_\Delta^*}$ on each punctured tube.
Mayer--Vietoris and $H^2(X)=0$ show that $H^2(X_\Delta)\to H^2(X_\Delta^*)$ is injective.
If $\beta_{X_\Delta^*}$ extends over $X_\Delta$ for every critical value, Mayer--Vietoris gives a nonzero class on $X$, a contradiction.

Suppose that a full fiber is $mS$ with irreducible support.
We construct a divisor on a tube around $S$ whose class, corrected by a lift of $\alpha_F$, is a square-zero lift of $\beta_F$.
Let $p\colon\widehat X\to X_\Delta$, $s$, $x$ and the action of $E$ on $\widehat X$ be as in \cref{prop:translations}.
The function $s$ vanishes to first order along the reduced divisor $\widehat S$, so it is a submersion at the smooth points of $\widehat S$.
Choose a holomorphic section $\varsigma$ of $s$ through such a point, and shrink $\Delta$ such that $\varsigma$ is defined on the whole $s$-disk.
The map $(a,s)\mapsto a\cdot\varsigma(s)$ from the product of $E$ and the $s$-disk to $\widehat X$ is holomorphic and proper, because $E$ is compact.
By the proper mapping theorem \cite[Chapter~II, Theorem~8.8]{De12}, its image $H$ is an irreducible analytic subset of $\widehat X$.
For $s\ne0$, the intersection of $H$ with the fiber over $s$ is the orbit of $\varsigma(s)$.
By \cref{prop:translations}, the orbit map followed by $x$ is an isogeny followed by a translation.
So this orbit is an irreducible curve that $x$ maps onto $E_0$, and $H$ has dimension two.
Since $p$ is finite, $H_1=p(H)$ is an irreducible analytic hypersurface in $X_\Delta$, which we regard as a reduced divisor.

Let $F$ be a smooth fiber in the tube.
The map $p$ sends each of the $m$ fibers of $s$ over the roots of $s^m=t$ isomorphically onto $F$.
So $H_1\cap F$ is a union of at most $m$ curves, and each of them is mapped onto $E_0$ by $\varpi$.
In particular, $H_1$ does not contain $F$, and the class $c_1(\cO(H_1))$ restricts on $F$ to the class of the effective divisor $H_1|_F$ with these curves as components.
By \cref{prop:translations}, $\varpi$ is on $F$ the Albanese map followed by an isogeny and a translation.
Hence the Albanese map has positive degree on each of these curves.
Since $\alpha_F$ is the pullback of the positive generator, $\int_F\alpha_F\smile c_1(\cO(H_1))>0$.
Write the restriction of $c_1(\cO(H_1))$ to $F$ as $a\,\alpha_F+b\,\beta_F$ with rational numbers $a,b$.
The class $\alpha_F$ has square zero, because it is pulled back from a curve.
So $b=\int_F\alpha_F\smile c_1(\cO(H_1))>0$.

The class $\alpha_F$ lies in the exterior square of $H^1(F)$.
So the isomorphism $H^1(X_\Delta)\to H^1(F)$ in \cref{prop:translations} supplies a class $\tilde\alpha\in H^2(X_\Delta)$ that restricts to $\alpha_F$.
The class $\beta_1=b^{-1}\bigl(c_1(\cO(H_1))-a\,\tilde\alpha\bigr)$ in $H^2(X_\Delta)$ restricts to $\beta_F$.
The map $H^4(X_\Delta)\to H^4(F)$ is injective by pairing with $H_4$, since $[S]$ generates $H_4(X_\Delta)$ and $[F]=m[S]$.
The equality $[F]=m[S]$ follows by pulling back a radial arc from the center to a regular value, with local degree $m$ along the smooth part of $S$.
Since $\beta_1^2$ restricts to $\beta_F^2=0$, we get $\beta_1^2=0$.
By the uniqueness in \cref{lem:lift}, $\beta_1$ restricts to $\beta_{X_\Delta^*}$, which therefore extends over $X_\Delta$.

It remains to consider the reducible support $S=S_0\cup S_1$.
Put $D=(S_0\cap S_1)_{\mathrm{red}}$ and let $e_0,e_1$ be the meridians in $H_1(X_\Delta^*)$.
Their images in $H_1(X_B)$ are independent by the meridian basis in the proof of \cref{lem:components}, applied to the critical values.
Filling kills precisely their span by \cref{subsec:meridians}, so $H^1(X_\Delta)$ has dimension one.
Let $\mu\in H^1(X_\Delta,\Z)$ represent the germ at the center of the section $\gamma$ of $R^1f_*\Z$ in \cref{lem:sections}, so that $\iota(\mu)=\beta|_{X_\Delta}$.
Its restriction to $X_\Delta^*$ spans the annihilator of the meridians and is nonzero on $F$.
For each $i$, let $g_i\colon Z_i\to S_i$ be a resolution through the normalization that is an isomorphism over the regular locus of $S_i$.
We claim that
\begin{equation}\label{eq:component-h1}
 g_i^*\mu\ne0,\qquad b_1(S_i)=1.
\end{equation}
For $j\ne i$, the divisor $g_i^*S_j$ is nonzero and effective with zero rational Chern class.
A positive tensor power of $\mathcal O_X(S_j)$ belongs to $\Pic^0(X)$.
By \cref{lem:bielliptic-monodromy}, its restriction to the tube is the exponential of a complex multiple of $\iota(\mu)$.
If $g_i^*\mu=0$, the pullback of this tensor power to $Z_i$ would be trivial and have a section with zeros, which is impossible on the compact connected surface $Z_i$.

By \cref{lem:bielliptic-monodromy}, $R^1f_*\mathcal O_X=\mathcal O_{\PP^1}$.
For a surface, write $p_g=h^0(K)$ and $q=h^1(\cO)$.
The sheaf $R^2f_*\mathcal O_X$ is torsion since $p_g(F)=0$.
Its length is $\chi(X,\mathcal O_X)=0$ by Leray and Riemann--Roch, hence it vanishes.
Top-degree base change and the quotient sequence give $h^2(\mathcal O_{S_i})=0$.
Riemann--Roch on $X$ gives $\chi(\mathcal O_{S_i})=0$, so $h^1(\mathcal O_{S_i})=1$.
The real first cohomology injects into this complex line by \cref{lem:real-classes}.
If its image were the whole line, the restriction of this tensor power would be unitary flat.
Its pullback to $Z_i$ could not have a section with zeros by the maximum principle in flat frames.
This proves \eqref{eq:component-h1}.

\begin{lemma}\label{lem:boundary}
Let $f\colon X\to\PP^1$ satisfy the hypotheses of \cref{lem:bielliptic-monodromy}.
Let the central fiber over $\Delta$ have reducible support $S=S_0\cup S_1$ with two irreducible components.
Let $V$ and $\beta_{X_\Delta^*}$ be as in \cref{lem:lift}.
The image of $H^2(X_\Delta)$ in $H^2(X_\Delta^*)$ meets $\bigwedge^2V$ only in zero.
Consequently, $b_2(S)\le1$.
If $H^2(S)$ contains a nonzero square-zero class, then $\beta_{X_\Delta^*}$ extends over $X_\Delta$.
\end{lemma}
\begin{proof}
Regard a class in the intersection of the image of $H^2(X_\Delta)$ with $\bigwedge^2V$ as an alternating form on $H_1(X_\Delta^*)$.
We exhibit three bounding tori whose period pairs span $\bigwedge^2H_1(X_\Delta^*)$.
Since the class extends over $X_\Delta$, the form vanishes on the periods of every torus bounding in $X_\Delta$.
A normal circle over a loop in the smooth open part of $S_i$ gives such a torus.
One period is $e_i$, and by \eqref{eq:component-h1} the other can be chosen with nonzero $\mu$-period.
Here, a loop on $Z_i$ can be moved away from the exceptional and boundary curves, and a normal line over a circle is topologically trivial.

At a general point of a curve of $D$, take a small transverse plane.
Near such a point, the singular locus of $S_0$ is empty or equal to $D$, so a punctured branch of $S_0$ in this plane lies in the regular locus of $S_0$ off $D$.
A loop on the punctured branch about the crossing and its normal circle, chosen small, give another bounding torus.
The normal circle gives $e_0$, and the push-off of the loop gives a combination of $e_0,e_1$ with nonzero $e_1$ coefficient.
Indeed, local complement homology is generated by branch meridians, and those of the branches of $S_1$ are homologous to $e_1$.
The winding of a reduced local equation of $S_1$ on a push-off is its positive order on the parametrized branch.
To see that the pairs span, take a third basis vector $e_2$ with $\mu(e_2)=1$.
Modulo $\mathbb Q(e_0\wedge e_1)$ the first two pairs give nonzero multiples of $e_0\wedge e_2$ and $e_1\wedge e_2$.
The pair at the crossing generates $\mathbb Q(e_0\wedge e_1)$.

Hence the alternating form vanishes.
By injectivity and \cref{lem:lift}, the image of $H^2(S)$ has dimension at most one.
A nonzero class in the image can be scaled to $\beta_{X_\Delta^*}+v$ with $v\in\bigwedge^2V$.
Its square is $2\beta_{X_\Delta^*}v$, so if the square vanishes then $v=0$.
\end{proof}

Suppose first that a component of $D$ has normalization of positive genus.
Then $b_1(D)\ge2$.
By \eqref{eq:component-h1}, the common class $\mu$ shows that the image of $H^1(S_0)\oplus H^1(S_1)$ in $H^1(D)$ has dimension at most one.
Mayer--Vietoris gives a nonzero class in $H^2(S)$ restricting to zero on both components.
Its square vanishes because top cohomology is detected on the components.
Thus \cref{lem:boundary} gives the desired extension.

Suppose instead that every component of $D$ has rational normalization.
We prove $b_2(S)\ge2$, contradicting \cref{lem:boundary}.
Let $\pi_i\colon Z_i\to P_i$ be a minimal model and put $A_i=g_i^*S_j$ for $j\ne i$, so $g_i$ maps the support of $A_i$ onto $D$.
Write $A_{P_i}=(\pi_i)_*A_i$.
The difference $A_i-\pi_i^*A_{P_i}$ is exceptional with zero rational class.
The negative definiteness of the exceptional intersection matrix gives $A_i=\pi_i^*A_{P_i}$, so $A_{P_i}>0$.
Thus $P_i$ is non-Kähler, since it contains a nonzero effective divisor of zero class.

The quotient associated with normalization has support of dimension at most one, so $H^2(\mathcal O_{S_i})$ surjects onto the corresponding cohomology of the normalization.
The same holds for the resolution by Leray, since the degree-one higher direct image is supported at points and the fibers have dimension at most one.
Hence $p_g(P_i)=0$.
The classification and Noether's formula give $\chi(\mathcal O_{P_i})\ge0$ \cite[Chapter~VI, Theorem~1.1 and Table~10, pp.~243--245]{BHPV04}.
For class VII, this uses $b_1=q=1$ and $p_g=0$.
For Kodaira and properly elliptic surfaces, it uses $c_1^2=0$ and $c_2\ge0$.
Thus $q(P_i)\le1$.
By \eqref{eq:component-h1}, $b_1(P_i)=b_1(Z_i)\ge1$, so $q(P_i)=1$ by \cref{lem:real-classes}.
Equality $b_1(P_i)=2$ is excluded by the same unitary flatness argument on $Z_i$, since blowing up preserves $q$.
Hence $b_1(P_i)=1$ and $\chi(\cO_{P_i})=0$.

If $b_2(P_i)=0$, then $P_i$ is Hopf or has an elliptic fibration by \cref{fact:class-vii} and the classification.
Indeed, $P_i$ has a curve, whereas Inoue surfaces have none \cite[p.~269 and \S\S2--4]{In74}.
Secondary Kodaira surfaces admit elliptic fibrations \cite[p.~245]{BHPV04}.
Every curve on $P_i$ is smooth elliptic, and every nonzero class in $H^1(P_i)$ restricts nontrivially to the curve.
For a Hopf surface, adjunction gives arithmetic genus one, and a rational curve would lift to $\mathbb C^2\setminus\{0\}$, which is impossible.
If a nonzero class in $H^1(P_i)$ restricted to zero on the curve, a finite cover of the curve would lift to $\mathbb C^2\setminus\{0\}$, contradicting compactness.
For a minimal elliptic surface, the base is rational since $b_1=1$.
Intersection with a fiber excludes horizontal curves, and \cref{fact:elliptic-fibres} makes every fiber a multiple of a smooth elliptic curve because the Euler number is zero.
A class in $H^1(P_i)$ vanishing on a smooth fiber comes from the punctured base over the regular locus.
It has zero period around each meridian, which projects with nonzero winding.
Since the base is rational, the class vanishes.
If a class vanished on a reduced fiber, local retraction would give vanishing on a nearby smooth fiber as well.
The strict transform in $Z_i$ of a component of $A_{P_i}$ would then map under $g_i$ to neither a point nor a rational curve, although its image lies in $D$.

Hence $d_i=b_2(P_i)>0$.
Since $e(P_i)=d_i$ and $\chi(\cO_{P_i})=0$, Noether's formula gives $K_{P_i}^2=-d_i$.
Thus $P_i$ is of class VII, since minimal Kodaira and properly elliptic surfaces have $K^2=0$.
Enoki's theorem applies to the minimal class VII surface $P_i$ because $(A_{P_i})^2=0$ \cite[(0.4) and Main Theorem, pp.~453--454; (2.1), p.~457; Proposition~3.4, p.~459]{En81}.
The divisor $A_{P_i}$ is a positive multiple of a cycle of rational curves.
The complement $U_i$ of the cycle has a holomorphic map $r_i\colon U_i\to\Gamma_i$ onto an elliptic curve that makes it an affine line bundle.
That is, a line bundle $N_i$ on $\Gamma_i$ acts on $U_i$ by translations along the fibers of $r_i$, simply transitively on each fiber, and $N_i$ has degree $-d_i$.
Adjunction gives degree zero for $K_{P_i}$ on every component of the cycle, including the nodal rational curve when $d_i=1$.

Let $C_0$ be an irreducible curve on $P_i$ that is not a component of the cycle.
Since $A_{P_i}$ has zero rational class, $A_{P_i}\cdot C_0=0$.
Since $A_{P_i}$ is effective and does not contain $C_0$, the curve $C_0$ does not meet the cycle, so $C_0\subset U_i$.
The fibers of $r_i$ are affine lines and contain no compact curve, so $r_i$ maps $C_0$ onto $\Gamma_i$.

We show that $U_i$ contains at most one compact irreducible curve.
Suppose that $C_0\ne C_1$ are two such curves.
Let $\widetilde R$ be the normalization of an irreducible component of dimension one of their fiber product over $\Gamma_i$, and let $\nu\colon\widetilde R\to\Gamma_i$ be the induced finite map, of degree $\delta>0$.
The two projections give holomorphic maps $u_0,u_1\colon\widetilde R\to U_i$ over $\nu$, which differ at a general point because $C_0\cap C_1$ is finite.
Their difference is a nonzero holomorphic section of $\nu^*N_i$, which is impossible because this bundle has degree $-\delta d_i<0$.

Suppose that such a curve $C_0$ exists, and let $\widetilde C_0$ be its normalization.
The fibers of $r_i$ are affine lines, so $r_i^*\colon H^1(\Gamma_i)\to H^1(U_i)$ is an isomorphism.
The pullback $H^1(\Gamma_i)\to H^1(\widetilde C_0)$ is injective, because $\widetilde C_0\to\Gamma_i$ is finite and surjective.
The restriction $H^1(P_i)\to H^1(U_i)$ is injective, because the complement of a curve in a connected manifold has a fundamental group that maps onto that of the manifold.
Hence every nonzero class in $H^1(P_i)$ has nonzero pullback to $\widetilde C_0$.

The class $\pi_i^*c_1(K_{P_i})$ is nonzero because $K_{P_i}^2=-d_i$.
Every irreducible curve on $Z_i$ is exceptional for $\pi_i$ or the strict transform of a component of the cycle or of $C_0$.
Let $C_0'$ be the strict transform of $C_0$, if this curve exists.
The class $\pi_i^*c_1(K_{P_i})$ has degree zero on every other curve of $Z_i$, and every other curve is rational.
The class $g_i^*\mu$ is not zero by \eqref{eq:component-h1}, and $\pi_i^*$ is an isomorphism on $H^1$.
The normalization of $C_0'$ is $\widetilde C_0$, so $g_i^*\mu$ has nonzero pullback to $\widetilde C_0$ by the preceding paragraph.
Hence $g_i(C_0')$ is a curve whose normalization has positive genus.
Otherwise, the map from $\widetilde C_0$ would factor through a point or a rational curve, and this pullback would vanish.

We show that there is a class $c_i\in H^2(S_i)$ with $g_i^*c_i=\pi_i^*c_1(K_{P_i})$ and with zero restriction to $D$.
Let $L$ be the union of $D$ with the singular locus of $S_i$, and put $\widehat L=g_i^{-1}(L)$.
Both are compact analytic sets of dimension at most one, and $g_i$ restricts to a homeomorphism from $Z_i\setminus\widehat L$ onto $S_i\setminus L$.
By \cref{subsec:tools}, the pairs $(S_i,L)$ and $(Z_i,\widehat L)$ are triangulable, so their relative cohomology is the reduced cohomology of the quotients $S_i/L$ and $Z_i/\widehat L$.
The map $g_i$ induces a homeomorphism between these quotients.
Therefore $g_i^*\colon H^j(S_i,L)\to H^j(Z_i,\widehat L)$ is an isomorphism for all $j$.

Comparing the exact sequences of the two pairs gives an exact sequence
\[
 H^2(S_i)\longrightarrow H^2(Z_i)\oplus H^2(L)\longrightarrow H^2(\widehat L),
\]
where the second map is the difference of the restrictions.
So classes $a\in H^2(Z_i)$ and $b\in H^2(L)$ with the same image in $H^2(\widehat L)$ come from one class in $H^2(S_i)$.

For a compact analytic set of dimension at most one, a class in rational cohomology of degree two is determined by its degrees on the irreducible components of dimension one, and all degrees occur.
Indeed, the normalization of the one-dimensional part is a homeomorphism outside finite sets, and finite sets have no cohomology in degrees one and two.
Put $a=\pi_i^*c_1(K_{P_i})$.
Let $b\in H^2(L)$ have degree zero on every component of $L$, except on $g_i(C_0')$ when $C_0'$ exists and lies in $\widehat L$.
On $g_i(C_0')$, let the degree of $b$ be the degree of $a$ on $C_0'$ divided by the degree of the map $C_0'\to g_i(C_0')$.
Then $a$ and $g_i^*b$ have the same degree on every one-dimensional component of $\widehat L$.
Indeed, such a component other than $C_0'$ is rational, so $g_i$ does not map it onto $g_i(C_0')$.
Both degrees are then zero.
On $C_0'$, the degrees agree by the choice of $b$.
The curve $g_i(C_0')$ is not a component of $D$, because every component of $D$ has rational normalization.
So $b$ vanishes on $D$, and the exact sequence gives the class $c_i$.
It is not zero, because $g_i^*c_i\ne0$.

Finally, the Mayer--Vietoris sequence of $S=S_0\cup S_1$ with $S_0\cap S_1=D$ contains
\[
 H^2(S)\longrightarrow H^2(S_0)\oplus H^2(S_1)\longrightarrow H^2(D).
\]
The pairs $(c_0,0)$ and $(0,c_1)$ map to zero in $H^2(D)$, so they are the restrictions of two classes in $H^2(S)$, which are linearly independent.
Hence $b_2(S)\ge2$.
This contradicts \cref{lem:boundary} and completes the proof of the inequality in \cref{thm:bound}.
\section{Equality and relative Albanese maps}\label{sec:kawai}

A single construction gives equality in \cref{thm:bound} and proves \cref{prop:kawai}.
Let $P$ be a bielliptic surface.
Write $P=(E'\times E'')/G$ as in \cref{subsec:surfaces}.
The linear parts $\rho_g$ act on the period lattice of $E''$.

Choose a period basis $p,q$ of $E'$ with $\operatorname{Im}(q/p)>0$ and a primitive period $l$ of $E''$.

We make the two local modifications in \cref{tab:modifications}, with base coordinates $t$ at zero and $1/t$ at infinity.
\begin{table}[ht]
\centering
\caption{Choices in the two modifications.}\label{tab:modifications}
\begin{tabular}{@{}llll@{}}
\toprule
Base point & Elliptic bundle fiber & Blown-up factor & Period at a center\\
\midrule
$0$ & $E'$ & $E''$ & $p$\\
$\infty$ & $E''$ & $E'$ & $\rho_g l$ at the $g$-translate\\
\bottomrule
\end{tabular}
\end{table}

In each case, blow up the product of the indicated factor with a disk at a free $G$-orbit in its central fiber.
Let $R$ be an exceptional curve with local equation $r=0$ and period $\lambda$ as in \cref{tab:modifications}.
Over the complement of the exceptional curves, use the product with the indicated elliptic bundle fiber, with coordinate $u$.
Near $R$, use a product with elliptic coordinate $w$ and identify the two products off $R$ by
\begin{equation}\label{eq:modification}
 u=w-\frac{\lambda}{2\pi i}\log r.
\end{equation}
Changing $r$ by a unit changes $w$ by a holomorphic translation, and equality of $u$ off the divisor gives the cocycle condition.
This constructs a smooth principal elliptic bundle over the blowup, proper over the disk and equal to the product away from the central fiber.

For each exceptional curve $R$, write $r_R$ for its local equation and $\lambda_R$ for its period.
The diagonal action of $G$ extends to the bundle.
Indeed, if $u\mapsto L_g u+k$ and the chosen periods satisfy $\lambda_{gR}=L_g\lambda_R$, then the action on $w$ is
\[
 w\longmapsto L_gw+k+\frac{\lambda_{gR}}{2\pi i}
 \log\left(\frac{r_{gR}\circ g}{r_R}\right).
\]
The ratio is a unit, and the group law follows by density.
The action is free off the exceptional curves by translation on $E'$ and over them because the centers form a free orbit.

Over $\mathbb C^*$, take the product with $E'\times E''$ and identify it with the punctured models using their product coordinates.
At zero, use one additional translation, so that the global $E'$ coordinate is
\begin{equation}\label{eq:extra-translation}
 v=u+\frac{q}{2\pi i}\log t.
\end{equation}
This translation commutes with $G$.
Gluing and taking the free quotient gives a smooth compact threefold $M$ with a proper map $\varphi\colon M\to\PP^1$.
Properness is local over the base.
At each of zero and infinity, the strict transform gives one component and the orbit of exceptional curves gives the other.
They are smooth and meet transversely along one elliptic curve, since the stabilizer of each center is trivial.
Every other fiber is $P$.

We compute rational homology.
Put $M^\circ=\varphi^{-1}(\mathbb C^*)=P\times\mathbb C^*$ and $\widetilde M^\circ=E'\times E''\times\mathbb C^*$, so that $M^\circ=\widetilde M^\circ/G$.
Write $W_0$ and $W_\infty$ for the two elliptic bundles over the blown-up surfaces, before the quotient by $G$.
Each of them contains the part of $\widetilde M^\circ$ over a punctured disk as the complement of its central fiber.
Let $\eta$ be the class of the positive loop about zero in $\mathbb C^*$, and write $\Lambda'$ and $\Lambda''$ for the rational first homology of $E'$ and $E''$.
The rational homology of $\widetilde M^\circ$ is the exterior algebra of $\Lambda'\oplus\Lambda''\oplus\mathbb Q\eta$.
By transfer, the rational homology of $M^\circ$ is its space of coinvariants under $G$.
The group $G$ acts as the identity on $\Lambda'$ and on $\eta$, because it acts on $E'$ by translations.
On $\Lambda''\otimes\mathbb R=\mathbb C$, an element $g$ acts by multiplication by the root of unity $\rho_g$.
This map has determinant one, and for $\rho_g\ne1$ it has no nonzero fixed vector.
So $\bigwedge^2\Lambda''$ is invariant, and the coinvariants of $\Lambda''$ and of its products with $\Lambda'$ and $\eta$ vanish.
Hence
\[
 H_1(M^\circ)=\Lambda'\oplus\mathbb Q\eta,\qquad
 H_2(M^\circ)=\bigwedge\nolimits^2\Lambda'\oplus\bigwedge\nolimits^2\Lambda''
 \oplus(\Lambda'\otimes\mathbb Q\eta).
\]

We compute the classes in $\widetilde M^\circ$ of the meridians of the four components of the critical fibers and project them.
Since $G$ acts freely, a transverse disk in $W_0$ or $W_\infty$ maps to a transverse disk in $M$.
At zero, $(u,z,t)$ are coordinates near a general point of the strict transform.
On the meridian, $t$ goes once around zero while $u$ and $z$ are fixed.
By \eqref{eq:extra-translation}, $v$ increases by $q$, so the class of the meridian is $\eta+q$.
Near a general point of the exceptional component over a curve $R$, take $r=t$.
Coordinates are $w$, $t$ and the ratio of a local coordinate of $E''$ at the center to $t$.
On the meridian, $t$ goes once around zero while the other two coordinates are fixed, and the point of $E''$ moves on a contractible loop.
By \eqref{eq:modification}, $u$ decreases by $p$, and by \eqref{eq:extra-translation}, $v$ changes by $q-p$.
So the class of the meridian is $\eta+q-p$.
At infinity, the base coordinate is $1/t$ and there is no additional translation.
The same computation gives the classes $-\eta$ for the strict transform and $-\eta-\rho_gl$ for the exceptional curve at the $g$-translate.
Both map to $-\eta$ in $H_1(M^\circ)$.
The three classes $\eta+q$, $\eta+q-p$ and $-\eta$ span $H_1(M^\circ)$, because $p,q$ is a basis of $\Lambda'$.
\Cref{fig:two-fibers} shows the four components with these classes.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small,line cap=round]
 \draw[thick] (-.9,3)--(.75,.4);
 \draw[thick,densely dashed] (.9,3)--(-.75,.4);
 \fill (0,1.58) circle (1.6pt);
 \node[above] at (-.95,3) {$\eta+q$};
 \node[above] at (1.05,3) {$\eta+q-p$};
 \draw (4,.4)--(4,3) node[above] {$P$};
 \begin{scope}[shift={(8,0)}]
  \draw[thick] (-.9,3)--(.75,.4);
  \draw[thick,densely dashed] (.9,3)--(-.75,.4);
  \fill (0,1.58) circle (1.6pt);
  \node[above] at (-.95,3) {$-\eta$};
  \node[above] at (.95,3) {$-\eta$};
 \end{scope}
 \draw[->] (2,.25)--(2,-.55) node[midway,right] {$\varphi$};
 \draw (-1.3,-.9)--(9.3,-.9) node[right] {$\PP^1$};
 \fill (0,-.9) circle (1.6pt) node[below=2pt] {$0$};
 \fill (4,-.9) circle (1.6pt) node[below=2pt] {$t$};
 \fill (8,-.9) circle (1.6pt) node[below=2pt] {$\infty$};
\end{tikzpicture}
\caption{The two critical fibers of $\varphi$, shown schematically. Solid lines are strict transforms, dashed lines are exceptional components, and each dot over $0$ or $\infty$ is an elliptic curve. The labels over $0$ and $\infty$ are the images of the meridians in $H_1(M^\circ)$.}\label{fig:two-fibers}
\end{figure}

The map $H_2(M^\circ)\to H_2(M)$ is zero.
To see this, let $W$ be $W_0$ or $W_\infty$, and let the elliptic curve $A$ be its structure group, which is $E'$ at zero and $E''$ at infinity.
Let $\xi$ be a loop in $A$ and let $N$ be a transverse disk with boundary a meridian $n$.
The map $(\vartheta,y)\mapsto\xi(\vartheta)\cdot y$ from the product of the circle and $N$ to $W$ is a chain whose boundary is the torus $(\vartheta,\vartheta')\mapsto\xi(\vartheta)\cdot n(\vartheta')$ in $\widetilde M^\circ$.
In the product coordinates of $\widetilde M^\circ$, the curve $A$ acts by translation of one factor.
So this torus represents the product of the classes of $\xi$ and $n$ in the exterior algebra.
Hence this product maps to zero in $H_2(W)$, and its image in $H_2(M^\circ)$ maps to zero in $H_2(M)$.

At zero, this holds for $\xi\wedge(\eta+q)$ and $\xi\wedge(\eta+q-p)$ with $\xi\in\Lambda'$, hence for their difference $\xi\wedge p$.
For $\xi=q$, the class $q\wedge p$ spans $\bigwedge^2\Lambda'$.
The classes $p\wedge(\eta+q)$ and $q\wedge(\eta+q)=q\wedge\eta$ then show that $p\wedge\eta$ and $q\wedge\eta$ map to zero, and these span $\Lambda'\otimes\mathbb Q\eta$.
At infinity, this holds for $\xi\wedge\eta$ and $\xi\wedge(\eta+l)$ with $\xi\in\Lambda''$, hence for $\xi\wedge l$.
For $\xi$ independent of $l$, this class spans $\bigwedge^2\Lambda''$.
So all three summands of $H_2(M^\circ)$ map to zero.

The map $\varphi$ is a fibration of a threefold, and $\{0,\infty\}$ contains its critical values.
The first part of the proof of \cref{lem:components} does not use the conditions on the Betti numbers.
It shows that the four transverse disks form a basis of $H_2(M,M^\circ)$.
The same duality \cite[Theorem~3.44]{Ha02} gives $H_1(M,M^\circ)\cong H^5(\varphi^{-1}\{0,\infty\})=0$, because the two critical fibers have real dimension four.
The exact sequence of the pair therefore reads
\[
 0\longrightarrow H_2(M)\longrightarrow\mathbb Q^4\longrightarrow H_1(M^\circ)\longrightarrow H_1(M)\longrightarrow0,
\]
where the middle map sends the disks to the meridians.
This map is surjective onto the three-dimensional space $H_1(M^\circ)$, so $b_1(M)=0$ and $b_2(M)=4-3=1$.

The Euler number is additive for the decomposition of $M$ into $M^\circ$ and the two critical fibers, when $M^\circ$ is counted with compact supports.
The contribution of $M^\circ=P\times\mathbb C^*$ is zero, because the Euler number of $\mathbb C^*$ with compact supports is zero.
A critical fiber is the union of two smooth surfaces that meet along an elliptic curve.
Each of these surfaces is a principal elliptic bundle over a compact curve or a quotient of such a bundle by the free action of $G$.
So both surfaces and the elliptic curve have Euler number zero, and $e(M)=0$.
Poincar\'e duality gives $e(M)=2-2b_1(M)+2b_2(M)-b_3(M)$, hence $b_3(M)=4$.

The restriction of $H^2(M,\mathbb Q)$ to a smooth fiber is zero, since $H_2(P)\to H_2(M)$ factors through $H_2(M^\circ)$.
A horizontal prime divisor would meet a general fiber in a nonzero effective divisor of zero rational class.
This contradicts integration against a Kähler form on the finite quotient of the product.
Thus every divisor is vertical.
The polar divisor of a meromorphic function does not meet a general fiber, so the function is holomorphic near this compact connected fiber and constant on it.
Hence the function descends meromorphically to $\PP^1$, as follows also from local sections at general points of the reduced components.
Therefore $\varphi$ is the algebraic reduction, proving the equality assertion of \cref{thm:bound}.

\begin{proof}[Proof of \cref{prop:kawai}]
Let $C\to\PP^1$ be finite and surjective from a smooth connected curve, and normalize the pullback of $M$.
Choose a point of $C$ over zero and a coordinate $s$ with $t=s^d$.
At smooth points of the reduced central components, the pulled-back product charts are already smooth and unchanged by normalization.
Let $\Psi$ be a meromorphic map to a complex space, constant on each Albanese fiber of a general surface fiber.
Near general points of both components, $\Psi$ is holomorphic.
We work in local lifts through the free quotient.

Take sections through the strict transform away from the exceptional curves, with $z$ fixed and $u=a$ varying in a small disk in $E'$.
Take another section through a general point of an exceptional component.
Set $r=t$ and $w=b$, and hold the ratio of a local coordinate at the center to $t$ fixed.
Shrink the disks so that the evaluations of $\Psi$ are holomorphic through $s=0$.
By \eqref{eq:modification} and \eqref{eq:extra-translation}, the $E'$ coordinates of the two sections differ by
\[
 b-a-\frac{p}{2\pi i}\log(s^d).
\]
The terms from the additional translation cancel.
For each fixed $a$, the difference vanishes in $E'$ for infinitely many $s\to0$.
Indeed, choose lifts of $a,b$ and take the $d$th roots of
\[
 \exp\left(2\pi i\frac{b-a+jq}{p}\right),\qquad j\longrightarrow+\infty.
\]
At these points, the two sections have the same Albanese value.
All but finitely many of them lie over general points of $C$, and there the hypothesis gives equal values of $\Psi$.

The inverse image of the diagonal under the two evaluations is analytic in the disk and contains a sequence tending to zero.
The evaluations therefore agree identically.
Varying $a$ fills an open set of Albanese values on each general fiber over this disk.
Since $\Psi$ is constant along Albanese fibers there, it is constant on a nonempty open subset and hence on the whole surface as a meromorphic map.

Let $U$ be the complement in $C$ of the preimages of zero and infinity.
On $P\times P\times U$, remove the two inverse images of the indeterminacy locus of $\Psi$ on $P\times U$.
The complement is connected.
The two evaluations agree over the punctured disk, so their analytic equalizer is the entire complement.
Thus $\Psi$ is constant on a general surface fiber over $C$.
\end{proof}

The examples also compare with the claims of Kawai \cite[Theorem~1, p.~604; Proposition~2, p.~605; corollary, p.~608]{Ka69}.
The map $\varphi$ induces an isomorphism of meromorphic function fields.
Its bielliptic fibers have $b_1=2$, irregularity one, $\kappa=0$ and a nontrivial torsion canonical bundle.
They are outside the seven classes listed in the theorem even up to bimeromorphism, and they contradict the corollary for elliptic surfaces with a positive multiple of the canonical bundle trivial.
By \cref{prop:kawai}, the relative Albanese assertion of the proposition fails even under the function-field hypothesis.
\section{Proofs of the reduction theorems}\label{sec:proofs}

We first deduce the dichotomy in \cref{thm:dichotomy}, then apply it to the algebraic reduction in \cref{thm:main}.

\begin{proof}[Proof of \cref{thm:dichotomy}]
By \cref{lem:reduction-curve}, $f$ is a fibration.
By \cref{prop:all-fibres}, all smooth fibers belong to the same one of six classes.
\Cref{prop:inoue,prop:kodaira} exclude Inoue surfaces and both types of Kodaira surfaces.
Bielliptic fibers would give $b_2(X)\ge1$ by \cref{thm:bound}.
Thus all smooth fibers are complex tori or all are Hopf surfaces.
In the Hopf case, \cref{prop:hopf} gives $e(X)=0$ and $b_3(X)=2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
By \cref{prop:holomorphic}, $b_1(X)=b_3(X)=0$, $e(X)=2$, $a(X)=1$ and the algebraic reduction is a fibration $f\colon X\to\PP^1$.
Since $e(X)>0$, every smooth fiber is a complex torus by \cref{thm:dichotomy}.

As in the proof of equality in \cref{thm:bound}, a horizontal irreducible hypersurface would cut out a nonzero effective divisor on a general fiber.
Its rational class vanishes because $H^2(X,\Q)=0$.
But a K\"ahler form on the torus has positive integral over this divisor, a contradiction.
\end{proof}

\begin{remark}\label{rem:other-cases}
Suppose $b_1(X)=b_2(X)=0$, $a(X)>0$ and $e(X)\ne0$.
Then the algebraic reduction is a fibration over $\PP^1$ whose smooth fibers are complex tori.
Indeed, \cref{fact:moishezon,lem:dimension-two,fact:nonholomorphic} exclude algebraic dimensions three and two and force the reduction to be holomorphic.
\Cref{lem:reduction-curve,thm:dichotomy} then apply.
\end{remark}

\begin{remark}\label{rem:tori}
In the torus case of \cref{thm:dichotomy}, take $\beta$ from \cref{lem:sections}, an irrational real $r$ and $L=\exp(2\pi ir\beta)$.
On each smooth fiber $F$, the bundle $L|_F\in\Pic^0(F)$ is nontrivial by \cref{lem:real-classes}.
A nonzero section of this nontrivial bundle would define a nonzero effective divisor of class zero.
As in the proof of \cref{thm:main}, integration against a K\"ahler form rules out such a divisor.
Hence $L|_F$ has no nonzero sections.
Both $T_X|_F$ and $(\Omega_X^1\otimes K_X)|_F$ are extensions of trivial bundles by trivial bundles, by the normal sequence and adjunction.
Thus \eqref{eq:fibre-vanishing} holds on every smooth fiber with this same $L$ for both bundles.
If $e(X)\ne0$, one of the two vanishings must fail at a critical fiber by \cref{lem:euler}.
\end{remark}

The following example of the Hopf case of \cref{thm:dichotomy} is based on \cite[Example~2.3, p.~83]{CDP98}.

\begin{example}\label{ex:hopf-fibres}
Let $(x,y)\in(\C^2\setminus\{0\})\times(\C^2\setminus\{0\})$ with $y=(y_1,y_2)$.
For $z\in\C$, define the action by
\[
z\cdot(x,y)=\bigl(e^zx,\,(e^{iz}y_1,e^{i\sqrt2z}y_2)\bigr).
\]
The norm of $e^zx$ is $e^{\operatorname{Re}z}|x|$.
The norm of the second component depends only on $y$ and $\operatorname{Im}z$.
As $\operatorname{Im}z$ increases from $-\infty$ to $\infty$, this norm decreases from $\infty$ to $0$ with nonzero derivative.
So every orbit meets $S^3\times S^3$ in exactly one point, and the map
\[
\C\times S^3\times S^3\to(\C^2\setminus\{0\})^2,\qquad(z,p)\mapsto z\cdot p,
\]
is an equivariant diffeomorphism.
Hence the action is free and proper, and the quotient $X$ is a threefold diffeomorphic to $S^3\times S^3$.
In particular, $b_1(X)=b_2(X)=0$, $b_3(X)=2$ and $e(X)=0$.

The map $(x,y)\mapsto[x]$ induces a holomorphic submersion $f\colon X\to\PP^1$.
Precisely the elements $z$ of $2\pi i\Z$ fix $x$.
Let $\psi$ be the contraction given by
\[
\psi(y_1,y_2)=(e^{-2\pi}y_1,e^{-2\sqrt2\pi}y_2).
\]
Thus every fiber of $f$ is the primary Hopf surface $F=(\C^2\setminus\{0\})/\langle\psi\rangle$.

We claim that every meromorphic function on $F$ is constant.
Its pullback to $\C^2\setminus\{0\}$ extends to a meromorphic function on $\C^2$ by Levi's theorem \cite[Chapter~II, Theorem~8.11, p.~121]{De12}.
Write the germ of the extension at $0$ as $g/h$ with holomorphic germs $g$ and $h$ without common factor.
Since $g/h$ is invariant under $\psi$, there is a holomorphic germ $u$ with $u(0)\ne0$, $g\circ\psi=ug$ and $h\circ\psi=uh$.
Write $u=u(0)e^v$ with $v(0)=0$.
Since $\psi$ is a contraction, the series $s=-\sum_{n\ge0}v\circ\psi^n$ converges near $0$.
It satisfies $s\circ\psi-s=v$.
After multiplying $g$ and $h$ by $e^{-s}$, we may assume that $u$ is constant.
Then only monomials $y_1^{j}y_2^{k}$ with $e^{-2\pi(j+\sqrt2k)}=u$ occur in $g$ and $h$.
Since $\sqrt2$ is irrational, at most one monomial satisfies this condition.
Hence $g/h$ is constant.

Therefore every meromorphic function on $X$ is constant on the general fiber of $f$.
Hence it is the pullback of a meromorphic function on $\PP^1$.
So $a(X)=1$, and $f$ is the algebraic reduction of $X$.
\end{example}

\end{document}